\documentclass[11pt]{article}
\usepackage[a4paper,margin=28mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,enumitem,graphicx,hyperref}
\hypersetup{colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}\newtheorem{question}[theorem]{Problem}
\newcommand{\OML}{\mathbf{OML}}\newcommand{\Eq}{\operatorname{Eq}}\newcommand{\Cent}{\operatorname{C}}
\title{Free, finite and complete orthomodular lattices:\\structural questions and equational boundaries}
\author{Joaquim Reizi Higuchi\\[2pt]
\small The Open University of Japan, School of Graduate Studies,\\
\small Natural and Environmental Sciences, Chiba, Japan\\[2pt]
\small ORCID: \href{https://orcid.org/0009-0006-1392-3770}{0009-0006-1392-3770}}
\date{25 December 2026\\[2pt]\small Version 0.5.7 --- DOI: \href{https://doi.org/10.5281/zenodo.25628734}{10.5281/zenodo.25628734}}
\begin{document}\maketitle
\begin{abstract}
The completion and free-word problems for orthomodular lattices have motivated the development of lattice completions, finite-model methods and algebraic approaches to quantum logic. We survey their relationships with free objects, finite subalgebras, Boolean amalgamation, representations, states, alternative equational signatures and categorical composition. Adjacent orthomodular posets, orthoalgebras and modular ortholattices are treated when their precise hypotheses illuminate the OML boundary. Particular attention is paid to the difference between a finitely generated quotient and a free lattice, between an orthomodular completion and an arbitrary embedding, and between finite countermodels and a separating class. We give elementary explanations of the implications of the recent orbit-obstruction and undecidability preprints. For the question of uncountable Boolean subalgebras of free orthomodular lattices, we present an explicit connection with universally compatible polynomials and distinguish its finite-parameter formulation from a three-generator extension problem. We conclude with structural classification and representation problems whose positive and negative resolutions require different methods.
\end{abstract}
\section{Introduction}
The closed subspaces of a Hilbert space carry a logical structure in which conjunction is intersection, disjunction is closed linear span, and negation is orthogonal complement. Birkhoff and von Neumann's work \cite{BvN} connected that structure with quantum propositions and geometry. Orthomodularity retains the decomposition available for nested projections while permitting a much wider family of algebraic models \cite{Kalmbach}. The survey of Harding and Wang \cite{HW} identifies related questions about completions, decision procedures and embedding. Their Problem~4 is a collection of structural questions, including finite subalgebras and the cardinalities of Boolean subalgebras of free orthomodular lattices. The purpose of the present survey is to examine the implications among structural problems in light of that programme and recent developments, not to replace a problem by a weaker one about a particular family of Hilbert models.

The common theme is the distinction between reconstructing a structure, extending it faithfully and controlling its equational theory. We first establish the structural toolkit, including horizontal-sum varieties and the reconstruction of lattices from Boolean contexts. The completion problem is then treated with its regular and nonregular variants. The geometric scaffold for free three-generated OMLs is explained in detail, followed by the distinction between free-word validity, uniform consequences and finite-diagram realizability. We analyze finite subalgebras and the uncountable Boolean-subalgebra problem, including the contrast between external diagonal extensions and direct products. Finally we compare state, incidence and projection representations and the original questions in the Harding--Wang programme. Throughout, proofs explicitly distinguish published classical results, recent preprint claims, elementary explanatory deductions, and research questions that remain open. No claim of priority is made for the explanatory deductions. The survey uses individually examined theorem and proof passages in a broad primary literature corpus; this does not mean that every proof of every source has been checked line by line.

\section{Algebraic background}
\begin{definition}
An ortholattice (OL) is a bounded lattice with an order-reversing involution $x\mapsto x'$ such that $x\wedge x'=0$ and $x\vee x'=1$. An orthomodular lattice (OML) is an OL satisfying
\[
 x\le y\quad\Longrightarrow\quad y=x\vee(y\wedge x').
\]
A modular ortholattice (MOL) is an OL satisfying the modular law. All Boolean algebras are MOLs; all MOLs are OMLs. We write $x\perp y$ when $x\le y'$ and $x\Cent y$ when $x=(x\wedge y)\vee(x\wedge y')$. In OMLs compatibility is symmetric. Unless explicitly specified otherwise, homomorphisms and subalgebras preserve both constants, both lattice operations and orthocomplementation.
\end{definition}
The implication defining orthomodularity is equivalent to an identity, by replacing $y$ with $x\vee y$. Thus the models form a variety $\OML$. We denote free algebras in this variety by $F_\kappa$, with generator set of cardinality $\kappa$. For a class $\mathcal K$, $\Eq(\mathcal K)$ is the set of identities valid under all assignments in all its members, and $\Eq_n(\mathcal K)$ restricts to at most $n$ variables. A finite presentation imposes further equations on a free algebra; its word problem is distinct from $\Eq_n(\OML)$. Similarly, an orthomodular poset (OMP) supports the joins of orthogonal pairs but need not have joins of arbitrary pairs; its morphisms will be specified separately in the representation sections.
\begin{proposition}\label{p:free}
Validity of an identity on $n$ variables in $\OML$ is equivalent to equality of its two distinguished term values in $F_n$. Every OML generated by $n$ elements is a homomorphic image of $F_n$.
\end{proposition}
\begin{proof}Freeness supplies a homomorphism to any evaluation algebra, taking the free generators to the selected values; it is surjective onto the generated subalgebra. Evaluation at the free generators provides the other implication.\end{proof}
For $a\in L$, the interval $[0,a]$ carries the relative complement $x\mapsto a\wedge x'$. The elements compatible with a fixed subset $S$ form a bounded sub-OML, denoted $\Cent_L(S)$. In particular, the compatibility centralizer of a finite Boolean subalgebra $B$ with atoms $b_1,\ldots,b_m$ is the product of the relative intervals $[0,b_i]$: each element is recovered by joining its mutually orthogonal slices. This applies inside every OML, not only in geometric models.

The Sasaki projection and its right adjoint are
\[
 \pi_a(x)=a\wedge(a'\vee x),\qquad \rho_a(y)=a'\vee(a\wedge y).
\]
Orthomodularity gives $a'\vee x=a'\vee\pi_a(x)$ and $\pi_a(z)=z$ for $z\le a$. Consequently $\pi_a(x)\le y$ iff $x\le\rho_a(y)$. Left adjoints preserve every supremum that exists; this fact is independent of completeness. Also $\pi_a(c)\le c$ implies $a\Cent c$. Indeed $u=\pi_a(c)$ then satisfies $u=a\wedge c$; writing $c=u\vee(c\wedge u')$ by orthomodularity and using $c\le a'\vee u$ shows $c\wedge u'=c\wedge a'$. This is precisely compatibility. Conversely compatibility yields $\pi_a(c)=a\wedge c$.

\begin{figure}[htbp]\centering
\[
\begin{array}{ccccc}
 \mathrm{BA}&\subsetneq&\mathrm{MOL}&\subsetneq&\mathrm{OML}\subsetneq\mathrm{OL}\\[2mm]
 &&\rotatebox{90}{$\supseteq$}&&\rotatebox{90}{$\supseteq$}\\[-1mm]
 &&\mathrm{Hilb}_{\mathrm{fd}}&\subsetneq&\mathrm{Hilb}
\end{array}
\]
\caption{Classes in the bounded ortholattice signature. Here $\mathrm{Hilb}_{\mathrm{fd}}$ and $\mathrm{Hilb}$ denote the finite-dimensional and arbitrary-dimensional real or complex Hilbert lattices respectively, up to isomorphism. The all-Hilbert class is not generally a variety. Infinite-dimensional Hilbert lattices need not be modular; the two right-hand classes in the upper row are strictly larger because of nonmodular OMLs and nonorthomodular OLs.}
\label{fig:classes}
\end{figure}
\section{The structural hierarchy and its classical methods}
\label{s:structure}
\subsection{Why orthomodularity, rather than distributivity?}
There are two logically different roles of the order in a quantum event structure. The inequality $a\leq b$ expresses inclusion of events, whereas the additional relation $a\Cent b$ identifies simultaneously testable propositions. In a Boolean algebra these notions impose no restriction on simultaneous testing, and classical distributivity holds globally. In a Hilbert lattice for two distinct nonorthogonal lines $a,b$ in a plane, one has $a\wedge b=a\wedge b'=0$ but $a\wedge(b\vee b')=a$. It is the impossibility of distributing conjunction across this disjunction, not a failure of the defining operations of a lattice, that motivates the weakening of the Boolean laws.

The history therefore involves at least three independent transitions. The first is from ordinary set algebras to the closed-subspace lattices of Birkhoff and von Neumann. The second is from geometric examples to abstract ortholattices and orthomodular structures. The third is from complete geometric spaces to algebraic model classes defined by equations, where HSP constructions give many new members that have no faithful geometric realization. In particular, the completeness of a Hilbert space is an analytic assumption, whereas the modular law and orthomodular law are lattice assertions. Neither the existence of a normalized measure nor arbitrary complementation restores the modular law. In finite dimension the subspace lattice is modular, but it need not be finite as an algebra; in infinite dimension a failure of closedness of a linear sum may cause a modular failure. This distinction is central to the finite countermodel and completion problems treated below.

For comparison, the six-element ortholattice $O_6$ consists of bounds and two disjoint chains $0<a<b<1$ and $0<b'<a'<1$ with the indicated complement. It satisfies the ortholattice axioms: complementation exchanges the interiors of the chains, reversing each order. It fails orthomodularity since $a<b$, $b\wedge a'=0$, and $a\vee(b\wedge a')=a<b$. In contrast $MO_2$ is an orthomodular lattice with four incomparable proper elements paired by complementation. Its only nonequal comparable pairs involve a bound; the orthomodular law is immediate. This second lattice is even modular, for the modular law is automatic when its two comparable parameters are equal or one is a bound. Thus $O_6$ separates OL from OML, and $MO_2$ separates MOL from Boolean algebra, but neither separates MOL from OML.

The modular distinction can be seen without Hilbert analysis by horizontally joining two Boolean algebras with at least three atoms each, sharing only their bounds. If $0<a<c<1$ are in one summand and $b$ is proper in the other, then
\[
 c\wedge(a\vee b)=c\ne a=a\vee(c\wedge b).
\]
All order and complement operations within a summand are preserved, all cross-summand proper meets and joins are $0,1$, and any comparable proper pair lies in one summand. These observations prove directly that this is an OML. Such small models explain why the three classes cannot simply be equated, and they also show why the addition of unrelated noncommuting elements is not a faithful external-centralizer construction: cross-summand nontrivial elements are never compatible.

\subsection{Blocks and compatibility as a local Boolean structure}
A Boolean block means a maximal Boolean subalgebra. In an OML a finite family of pairwise compatible elements belongs to a Boolean subalgebra; by Zorn's lemma every such, possibly infinite, family is contained in a block. This is not a claim that every family of commuting pairs in a general orthomodular poset admits a common context. The OML assertion uses closure properties of compatibility and the distributivity with a common compatible element. For example, if $e$ is compatible with $x$ and $y$, the Foulis--Holland law gives
\[
 e\wedge(x\vee y)=(e\wedge x)\vee(e\wedge y).
\]
The hypotheses do not require $x\Cent y$. One must distinguish this law from the modular identity involving an arbitrary noncompatible mixed element. In quantum-logic proofs this distinction is routinely more important than whether an expression has a Boolean appearance.

For $e\in L$ define $C_e=\{x:x\Cent e\}$. The map
\[
 C_e\longrightarrow [0,e]\times[0,e'],\qquad
 x\longmapsto (x\wedge e,x\wedge e')
\]
is an OML isomorphism, with inverse $(u,v)\mapsto u\vee v$. To see the complement preservation, $u\vee v$ is an orthogonal join, and its orthocomplement, on the $e$ slice, is $e\wedge u'$ since $e\le v'$. The meet and join identities follow from the compatibility distributivity. For $e$ central this is a decomposition of the entire lattice. More generally it describes precisely a centralizer but does not decompose an arbitrary mixed element outside that centralizer.

For $x,y$ the four orthogonal pieces
\[
 x\wedge y,\quad x\wedge y',\quad x'\wedge y,\quad x'\wedge y'
\]
have join $c_0(x,y)$. The element $c_0$ commutes with each generator; on the interval beneath it, the restrictions of the two generators commute, and above its complement the four meets vanish. In particular $c_0=1$ iff $x\Cent y$. The complementary form $d(x,y)=c_0(x,y)'$ measures the noncommuting sector. Taking the centralizer of the generating pair and working in their generated subalgebra gives the two-factor normal form exploited in the free two-generator theorem. The two notions of centrality must be kept separate: $c_0(x,y)$ is central in the subalgebra generated by $x,y$, but it need not lie in the center of the ambient algebra. This simple fact invalidates proposed universal central-valued filters based just on pairwise commutators.

The same distinction appears at the level of finite presentations. An equation constraining the pair $x,y$ to commute says $d(x,y)=0$. The assertion that a further term $z$ is fixed by projection onto $d(x,y)$ is a different equation and says nothing about its compatibility with every generator. Consequently any proof based on successive commutator decompositions must specify the algebra to which centrality refers. The free algebra on three generators is exactly where two-variable simplifications cease to provide a normal form, as a third generator can fail to commute with the two-generator central part.

\subsection{A classified region of the variety lattice}
\label{s:hor}
Early work of Bruns and Kalmbach \cite{BK1,BK2} investigates the lattice of subvarieties rather than a single ambient algebra. This supplies a valuable positive model of what a structural classification can look like. Let $\mathcal H_s$ consist of the two-element Boolean algebra and horizontal sums of two or more nontrivial Boolean blocks. Each such sum is simple: if some nontrivial congruence identifies $u\ne v$, one of $u\wedge v',u'\wedge v$ or a defect of their Sasaki implications forces a nonzero element congruent to zero; for clarity one can use the direct argument that if the zero class is trivial then $\pi_{v'}(u)$ is in it whenever $u\equiv v$, so $u\le v$ and dually $v\le u$. If a proper nonzero element $a$ is congruent to zero, choose a proper $b$ in another block. Then $a\vee b=1\equiv b$, so $b'\equiv0$. Applying the cross-join relation to $b'$ and $a'$ gives $a'\equiv1$ as already known and, applying it to $b'$ and $a$, gives $1\equiv0$. The case where the zero class already contains $1$ is trivial. This verifies simplicity without relying on finiteness.

Any subalgebra of a horizontal sum is itself such a sum (possibly Boolean). For the simple finite members, the multiset of block sizes describes the entire isomorphism type. If $A,B$ are simple finite horizontal sums with at least two blocks, a bounded embedding $A\hookrightarrow B$ maps distinct blocks to distinct blocks: noncommuting proper elements remain noncommuting. Within a block an embedding is possible exactly when the number of source atoms does not exceed that of the target block: each source atom can be represented by a nonempty cell of a partition of the target atoms. Thus the embedding relation reduces to matching the integer block sizes. For each $k\ge2$ let $m_A(k)$ be the number of blocks of $A$ with at least $k$ atoms. Sorting the sizes, the matching exists exactly when $m_A(k)\le m_B(k)$ for all $k$.

\begin{theorem}[Bruns--Kalmbach 1971]\label{t:bk}
The lattice of subvarieties of $\mathrm{HSP}(\mathcal H_s)$ is isomorphic to the lattice of downsets of the finite simple horizontal sums ordered by bounded subalgebra embedding. Every such subvariety is generated by its finite members and has a finite equational basis.
\end{theorem}
The classification and its proof are in \cite[Thm.~1, Cor.~2 and the final finite-basis results]{BK1}. The proof of the downset assertion uses J\'onsson's lemma for congruence-distributive varieties. Here the underlying lattice operations provide the majority term
\[
 m(x,y,z)=(x\wedge y)\vee(y\wedge z)\vee(z\wedge x);
\]
it satisfies the three majority identities even without distributivity. Hence the congruence-distributive hypothesis of J\'onsson's lemma applies. If a finite simple horizontal sum is in the generated variety of a class of such finite sums, it occurs as a homomorphic image of a subalgebra of an ultraproduct. Horizontal-sum structure is expressible by the first-order condition that any incompatible pair has join one. Consequently the ultraproduct has the same structural property. Any non-Boolean subalgebra is simple, so a nontrivial simple non-Boolean homomorphic image of it is itself. The finite diagram of this target is expressible in finitely many operation equations and distinctness assertions; by the ultraproduct theorem it already embeds in a member of the original class. The Boolean cases cause no further obstruction because the two-element algebra embeds in every nontrivial OML. This is the mechanism behind the downset classification. The finite-basis assertion is stronger and uses the explicit equations in the cited paper; it does not follow from the majority operation alone.

For finite horizontal sums, the commutator $d$ is $0$ or $1$, so the universal three-variable identity
\[
 d(x,d(y,z))=0
\]
holds. Bruns--Kalmbach's Lemma~2 also shows that this identity characterizes the simple horizontal-sum class among subdirectly irreducible OMLs. Indeed its inner commutator is central, and a nontrivial center would produce a direct decomposition. Any nonzero inner commutator must thus be $1$, forcing the joins of incompatible pairs to be $1$. This argument applies to each subdirectly irreducible factor, and explains why a single equation with a center condition can be useful in a classification.

The subsequent study in \cite{BK2} examines varieties immediately above the one generated by $MO_2$. Its initial argument identifies the Boolean variety as the unique atom of the subvariety lattice and the $MO_2$ variety as a cover. The underlying observation is that every non-Boolean OML has a two-generated non-Boolean subalgebra, which by the free two-generated decomposition has $MO_2$ as a homomorphic image. Thus a non-Boolean variety must contain $MO_2$. This is a universal-algebraic statement; it is not the assertion that every non-Boolean OML contains a bounded copy of $MO_2$. For example $2\times MO_2$ admits a homomorphism onto $2$, and cannot have such a bounded subalgebra, as Section~\ref{s:freefinite} shows. The difference between subalgebra and quotient is indispensable here.

\begin{question}[Classification beyond horizontal sums]
Identify a non-horizontal-sum, finitely generated subvariety for which an effective description of the subdirectly irreducible members and a complete finite equational basis can be obtained; or prove that a proposed natural subvariety cannot have such a classification. In particular, distinguish a positive finite-basis result from generation by finite members.
\end{question}
This is a proposed research direction with an explicit successful precedent, not a statement that every non-horizontal-sum variety is unclassified. The central obstacle is no longer matching block sizes: overlapping Boolean blocks introduce mixed lattice operations, and the finite diagram of a quotient need not be realized in an original finite algebra. The positive strategy is to find a uniform representation of subdirectly irreducible factors with a finitary invariant controlling all term values; the negative strategy is to build unbounded independent obstructions, rather than merely prove a long particular identity false. The earlier classification supplies no automatic extension of either strategy when block intersections are nontrivial.

\subsection{Recovering the algebra from its contexts}
\label{s:reconstruction}
A second successful structural classification is reconstruction from the inclusion order of small Boolean subalgebras. For a Boolean algebra with $n$ atoms a subalgebra corresponds to a partition of the atoms. More subalgebra elements mean a finer partition, and the inclusion order is dual to the convention in which refined partitions are below coarser partitions. Some care with this duality is necessary: the bottom Boolean subalgebra is always the one with two elements. For a general OML $L$ write $\mathrm{Sub}(L)$ for its lattice of bounded subalgebras, and $\mathrm{BSub}(L)$ for the poset of Boolean subalgebras.

\begin{theorem}[Harding--Navara 2011]\label{t:reconstruct}
An order isomorphism $\mathrm{BSub}(L)\cong\mathrm{BSub}(M)$ of OMLs is induced by an OML isomorphism. The same holds for $\mathrm{Sub}(L)\cong\mathrm{Sub}(M)$. The inducing isomorphism is unique if $L$ has no four-element maximal Boolean blocks.
\end{theorem}
This is \cite[Thms.~4.1--4.2]{HN}. The proof first recovers the local Boolean algebra on each block from the order of its subalgebras and coordinates the local isomorphisms along their intersections. A four-element Boolean block is a special case because interchanging its two atoms induces the same action on its entire subalgebra lattice. When such a block is maximal it can be removed as a horizontal summand and reinserted with either orientation. This explains rather than merely records the uniqueness exception. Once the complement pairs and local orientations agree, the OML order is determined: a comparable pair belongs to a common Boolean block. The lattice is determined by that order. In the full subalgebra lattice the Boolean subalgebras themselves can be recognized by their lower intervals. The proof uses the two-generated OML: a non-Boolean subalgebra has a small non-Boolean substructure whose subalgebra lattice cannot be that of a Boolean algebra. Thus information about the Boolean contexts is not an approximation to the OML up to isomorphism; it is a complete invariant in this precise sense.

This result does not extend without qualification to all OLs. The example $O_6$ and $MO_2$ has exactly the same two four-element Boolean subalgebras and the entire six-element algebra as its only larger full subalgebra. The Boolean-posets and full subalgebra lattices are isomorphic, yet the original order relations are not. The proof's use of a common Boolean block for comparable elements is precisely the step that fails in $O_6$.

Harding, Heunen, Lindenhovius and Navara \cite{HHLN} extend the reconstruction to orthoalgebras. Their directions choose consistent local orientations of complementary pairs over the order of Boolean subalgebras, with the orthosum represented by the corresponding compatible triples. For a proper orthoalgebra (without maximal four-element blocks), Theorem~4.16 reconstructs the original orthoalgebra from its directions, and Theorem~5.16 characterizes the resulting full posets via tall orthodomains with enough directions. In the finite-height fragment, a point represents a four-element Boolean context, a line the three points of an eight-element context, and a plane the seven points of a sixteen-element context. Theorem~6.4 says the height-three truncation of $\mathrm{BSub}$, where height is measured from its least context, is recovered from this hypergraph, which in turn reconstructs proper orthoalgebras. Theorem~6.8 shows that for OMPs the planes are determined by the points and lines. The exception associated with isolated four-element contexts is visible in this representation and must not be confused with a loss of an OML lattice operation.

These results change the meaning of a classification problem. Recovering a specific algebra from all its contexts does not mean deciding whether a finite context diagram embeds in a Hilbert lattice. A context representation supplies qualitative logical constraints, whereas Hilbert embeddability requires projection realizability and, for OML embeddings, correctness of all mixed meets and joins. It also does not reduce the word problem to finite-height context data: the hypergraph of an infinite, finitely generated free algebra can itself be infinite and membership in an incidence relation need not be effective.

\begin{question}[Effective context reconstruction]
For finitely presented OMLs in a specified class with decidable equality, determine effective procedures for enumerating Boolean context hypergraphs and deciding whether a proposed finite labelled partial context map extends to an OML embedding. Identify explicit restrictions on the class guaranteeing decidability, or give a uniform reduction witnessing undecidability without altering the embedding signature.
\end{question}
The first task (enumeration) is easy under a decidable word problem and a recursive presentation: enumerate tuples of terms, test compatibility and the finite context diagram, and identify equivalent terms. The second is not settled by the reconstruction theorem. Faithful preservation of incidence can be an insufficient local condition for reflection of nonorthogonal order and preservation of mixed lattice operations. Thus the genuinely unresolved part is the extension/classification problem under concrete effective hypotheses; enumeration alone is not proposed as a major result.

\section{Completions and the orbit obstruction}
\subsection{Canonical, regular and arbitrary completions}
The MacNeille completion is characterized by simultaneous join and meet density. Its orthocomplementation extends that of an OL, but orthomodularity need not survive: for an incomplete real or complex inner-product space the lattice of finite-dimensional and orthogonally cofinite-dimensional subspaces supplies an example, because the biorthogonally closed subspaces form an OML only when the inner-product space is complete \cite{AA}. Nevertheless this finite--cofinite lattice embeds into the subspace lattice of the completed Hilbert space. The counterexample to MacNeille preservation is therefore not a counterexample to arbitrary embeddability.

The regular embedding problem is more restrictive. A regular embedding preserves all existing joins and meets. Harding's factorization result implies that a regular complete OML extension factors through the MacNeille completion by regular embeddings; in particular not all OMLs admit regular OML completions \cite[Thm.~3.8 and Cor.~3.9]{HW}. Canonical completion is a different dense and compact order extension. Its compactness requires that an inequality of meets and joins of original elements admit finite subfamilies witnessing it. Canonical completion is available for OLs but may again destroy orthomodularity \cite{HardingCanonical}; see also \cite[Thm.~3.13]{HW}. None of these three failures alone logically excludes a nonregular embedding into another complete OML.

The modular obstruction is historically instructive. Kaplansky's theorem on complete irreducible modular ortholattices \cite{Kaplansky} gives continuous-geometric dimension theory. A sequence of pairwise orthogonal, mutually perspective atoms in the finite--cofinite geometry violates finite normalized dimension in a directly irreducible modular complete host. In a general nonmodular host this argument does not produce a dimension function. It cannot settle the general OML problem merely by reusing its conclusion.
\subsection{Construction routes and their limits}
Kalmbach's construction $K(P)$ forms an OMP from a bounded poset and yields an OML for lattice input \cite{Kalmbach}. Its elements can be described by finite even chains with an orthocomplement given by symmetric difference with the chain of bounds. Consequently it provides a concrete source of nontrivial OML examples, but completing the underlying bounded lattice and then applying $K$ is different from extending an arbitrary OML. There is also a positive result specific to this construction: when $L$ is a bounded lattice and $C$ a lattice completion of it, $K(L)$ embeds into the MacNeille completion of $K(C)$, which is an OML \cite[Rem.~3.10]{HW}. This is a completion of a special class, not of arbitrary OMLs. The canonical-completion and Kalmbach examples explain why an order construction should be checked for the orthomodular law and preservation of original operations, rather than presumed faithful.

Bruns and Harding's Boolean amalgamation result \cite{BH} allows two OMLs over a common Boolean subalgebra to embed compatibly into an OML \cite[Thm.~3.17]{HW}. The original theorem in fact provides strong amalgamation (exact common intersection); see Section~\ref{s:tools}. Even for a complete Boolean algebra embedded over a block of an OML, completed joins need not be preserved in further extensions; iteration is not a completion theorem. An alternative structural description is Rump's structure group: an OML is recovered as an interval in its associated right lattice-ordered group with a distinguished singular order unit \cite{Rump}; see \cite[Thm.~3.20]{HW}. Rump's correspondence identifies completeness of the OML with Dedekind completeness of its structure group. Unlike an abelian group-valued measure it can retain the full lattice information. A group extension suitable for completion must preserve both the right lattice order and the distinguished singularity condition. This is precisely what would fail for an ordinary formal completion of the underlying group without that control.
\subsection{A direct countable obstruction}
Here is the central implication of the recent non-completability preprint \cite[Thm.~4.1]{Hcomplete}, reproduced to show exactly which infinite operation is used.
\begin{theorem}[Sasaki orbit obstruction]\label{t:orbit}
Let $L$ be an OML generated by a finite or countable set $S$. Suppose $a,t,X\in L$, $a\ne0$, $\pi_a\pi_X(t)=a$, and $w(t)\le a'$ for every finite composition $w$ of the projections $\pi_s$ with $s\in S$, including the empty composition. Put $\mathcal O=\{w(t):w\in S^*\}$. If $f:L\to C$ is an OML homomorphism and $\bigvee f[\mathcal O]$ exists in $C$, then $f(a)=0$.
\end{theorem}
\begin{proof}
Write $c=\bigvee f[\mathcal O]$. Stability under each $\pi_s$, finite term preservation, and Sasaki adjunction yield $\pi_{f(s)}(c)\le c$. Hence $c$ is compatible with all $f(s)$ and thus with $f(X)$. The orbit inequalities give $c\le f(a)'$, while $f(t)\le c$. By monotonicity and compatibility,
\[
 f(a)\le\pi_{f(a)}\pi_{f(X)}(c)
 =\pi_{f(a)}(f(X)\wedge c)\le\pi_{f(a)}(c)=0.
\]
\end{proof}
The argument neither assumes centrality in the entire target nor requires preservation of a join in the source. Since $\mathcal O$ is countable, a $\sigma$-complete target supplies exactly the supremum required. In \cite[Thm.~1.1 and Sec.~5]{Hcomplete}, Higuchi constructs a countably infinite three-generated source realizing the hypotheses, using a cofinite reduced product of finite-dimensional real subspace lattices. For each fixed finite projection word $w$, the coordinate inequality used in the orbit construction holds at all sufficiently large $N$ (in the cited public version, the bound is $N_w=|w|+2$). The proof requires one eventual tail for each fixed word, not pairwise distinct values of words or a single uniform tail for all words. In particular, repeated application of the same Sasaki projection is idempotent. Finite dimension of the coordinate spaces must not be confused with finiteness of their lattice carriers. This is an explicit preprint theorem claim, providing a negative answer to the OML parts of Harding--Wang Problems~1 and~2; the cited version records the absence of external review. The related comprehensive preprint \cite{Hcomprehensive} develops the orbit mechanism and ordered-field models.
\begin{question}[Free completion]
Does $F_3$ admit a bounded injective homomorphism into a $\sigma$-complete OML? More generally, characterize the free ranks that admit such an embedding.
\end{question}
The non-completability of a three-generated quotient in Theorem~\ref{t:orbit} does not answer this question. A direct attack would produce the orbit and nonzero $a$ in the free lattice itself, where all orbit inequalities must be universal OML identities. A transfer argument would instead require an actual bounded embedding of the obstructing lattice into $F_3$. The latter encounters a restriction discussed in Section~\ref{s:freefinite}. On the positive side, building a completion of the free generators independently does not suffice unless every lattice relation is preserved faithfully. Even an affirmative result would not contradict the existence of a non-completable free quotient.
\subsection{The difference between missing joins and a non-completable algebra}
\label{s:completiondetail}
For a poset $P$, write $X^u$ and $X^\ell$ for the upper and lower bounds of $X\subseteq P$. Its MacNeille completion can be realized as the lower sets $A=A^{u\ell}$, ordered by inclusion. The embedding sends $p$ to its principal ideal. Meets of cuts are intersections, and the join of a family is the closure of its union under $u\ell$. For an ortholattice $L$, the complement induces an order anti-isomorphism of the cut completion: a lower cut $A$ is sent to the lower bounds of $\{a':a\in A\}$, i.e.
\[
 A^*=(\{a':a\in A\})^\ell.
\]
In particular the formula agrees with the old complement on principal ideals. The meet $A\cap A^*$ is the bottom cut, since $x\in A\cap A^*$ implies $x\le x'$. Taking complements proves the join law. Orthomodularity, however, needs more than these conditions; an interval may acquire nonzero new elements without acquiring an appropriate orthogonal difference.

For comparison, the lattice of finite-dimensional and finite-orthocodimensional subspaces of an incomplete inner-product space $V$ has a Hilbert host $\overline V$. If $W$ is finite-dimensional in $V$ then it is closed in $\overline V$, and $W^\perp\cap V$ is dense in $W^\perp$ in $\overline V$: given $v_j\in V$ tending to $v\in W^\perp$, subtract the finite orthogonal projection onto $W$ to obtain the required approximants. It follows that $W\mapsto\overline W$ and $W^{\perp_V}\mapsto W^{\perp_{\overline V}}$ define a faithful map. Finite joins and meets are preserved: for two finite-dimensional subspaces this is immediate; for the two cofinite-dimensional cases it follows by duality; for one of each, intersection of the finite-dimensional subspace with the dense cofinite subspace can be evaluated by the same finite linear equations in both $V$ and $\overline V$. The remaining mixed join follows by duality. Thus the map is an OML embedding even if the MacNeille completion fails orthomodularity. This gives explicit evidence that arbitrary embedding can be a much weaker requirement than an order-density completion.

It is useful to separate the following four targets for a source $L$:
\begin{enumerate}
\item a complete OML containing $L$ as a join- and meet-dense subalgebra;
\item a complete OML containing $L$ as a regular subalgebra;
\item a complete OML containing $L$ faithfully with no requirements on existing joins;
\item a $\sigma$-complete OML containing $L$ faithfully.
\end{enumerate}
The first is equivalent to the MacNeille completion being an OML. For the second the regular factorization result of Harding implies equivalence with the first: the complete OML host contains the MacNeille completion regularly, hence it would have to be an OML. The implications from the second to the third and from the third to the fourth are immediate. They cannot be reversed merely by appealing to universality of the completion by cuts. Universal constructions come with a particular class of morphisms, and an arbitrary OML embedding is not required to be a morphism for existing infinite joins.

The completed-block strategy in Harding--Wang \cite[Rem.~3.18]{HW} has another exact logical feature. In a lattice, joins of every chain suffice for completeness (assuming choice): enumerate any subset by an ordinal, take running binary joins at successor stages and joins of the preceding increasing chains at limit stages. In an OML every chain is contained in a Boolean block. Harding--Wang \cite[Rem.~3.18]{HW} accordingly identify completeness of an OML with completeness of its blocks. Their proposed iteration must nonetheless preserve the joins completed in earlier stages. Even when a Boolean subalgebra is complete as an abstract Boolean algebra, an arbitrary embedding into a larger OML need not a priori be regular. One must track which joins are absolute in the growing ambient algebra. This is precisely the distinction between attaching complete Boolean objects and completing the original OML.

The Boolean amalgamation theorem makes it possible to attach a complete Boolean algebra along one Boolean subalgebra. It supplies no preservation theorem for an arbitrary later step. A noncompletable source satisfying the orbit hypotheses shows why a general procedure that makes every old countable join eventually absolute cannot exist. If applying amalgamation to a growing chain of OMLs were guaranteed to preserve those joins, the union produced by sufficiently long transfinite iteration would contradict the obstruction theorem. Thus the failure of an abstract completion procedure is not merely a technical inconvenience: some condition essential for the preservation of joins must fail for an explicit source.

\subsection{Why the orbit argument is qualitatively stronger than finite checks}
The decisive use of countability in Theorem~\ref{t:orbit} can be analyzed as an inductive closure construction. Let $S$ be finite and $D_0=t$ in a source OML. Put
\[
 D_{n+1}=D_n\vee\bigvee_{s\in S}\pi_s(D_n).
\]
By preservation of finite joins, $D_n$ is exactly the join of the orbit terms of word length at most $n$. Thus $D_n\le a'$ for each $n$ whenever all the prescribed finite orbit inequalities hold. If some stage stabilizes, $D_{n+1}=D_n$, then $D_n$ is compatible with all generators and with $X$. The calculation in the proof of the orbit obstruction gives $a=0$ already in the source. If $a\ne0$, every stage must be strictly larger. Hence the orbit obstruction requires an infinite-height source when there are finitely many generators. This gives a transparent reason that a search restricted to finite height cannot imitate the full obstruction, even though finite-dimensional coordinate models can be used to obtain it in a reduced product.

This also explains the difference between a finitely presented algebra and an algebra specified by infinitely many orbit inequalities. In a quotient of a free algebra by the equations $w(t)\le a'$ for all words, algebraic proofs of $a=0$ use only finitely many assumptions. To show a nonzero $a$ survives the quotient, it is enough to exhibit, for each finite subset of these assumptions, an evaluation satisfying the assumptions while $a\ne0$. Requiring one model to satisfy all infinitely many assumptions is stronger; a product modulo an eventually true filter can supply this. If the source has finite generators and all the orbit inequalities hold in the resulting quotient, the obstruction needs no countably infinitary operation in that quotient. Only the target's existence of an orbit join is used. Thus proof finiteness and semantic completeness play distinct roles.

The concrete reduced product in \cite{Hcomplete} is over a sequence of real finite-dimensional subspace lattices. The ideal of eventual equality is a congruence because all the operations have finite arity. A fixed finite term is evaluated coordinatewise; a finite family of equations true at every sufficiently large coordinate remains true in the quotient. At the same time an element represented by nonzero subspaces at all sufficiently large coordinates is not zero. This elementary quotient mechanism differs from forming a topological completion of a lattice and does not preserve infinite operations unless additional hypotheses are imposed. Nor does it prove that every source OML admits the same representation: it explicitly constructs a source with a particular orbit and is not a separating-family theorem for $F_3$.

\begin{question}[Geometry of orbit obstructions]\label{q:orbits}
For a finite tuple generating an OML, classify its countable Sasaki orbits whose join, if it existed in a faithful target, would contradict a specified finite projection relation. In particular, determine an effective criterion on a finitely presented OML that forces or excludes such an obstruction.
\end{question}
This is deliberately a narrower completion-classification programme than deciding embeddability into a complete OML in full generality. A sufficient criterion for failure, based on orbit inequalities, already exists. A necessary criterion would establish that every source not embeddable into a $\sigma$-complete OML admits such a witness, or an exact generalization of it. This implication has not been established here. The state-based completion criterion gives a positive comparison but cannot be read as its converse. The research significance is to distinguish failure of lattice completion from failure of arbitrary complete extension by an intrinsic, finitely checkable or recursively specified invariant. The main obstacle is that the orbit stabilization criterion only becomes effective in a prescribed finite-height or individually computable source, not an arbitrary infinite presentation.

\begin{question}[Relative completion over an interface]
Let $L$ be an OML, $B\le L$ Boolean, and $B\hookrightarrow\widehat B$ an abstract Boolean completion. Characterize the pairs $(L,B)$ for which a bounded OML amalgam of $L$ and $\widehat B$ can be chosen to preserve selected existing joins in both sides, and identify conditions ensuring closure under further such extensions.
\end{question}
Without the selected-join preservation this is the already settled Boolean amalgamation theorem. With the preservation, an answer would provide an actual method of building a regular or join-controlled direct system. A negative answer should locate a finite collection of interfaces or a concrete countable set of joins obstructed by such preservation, not merely show that one attempted completion is incomplete. The orbit obstruction excludes a universal iteration working on all OMLs but does not classify the positive domain of this relative construction.

\section{Free-word problems and finite witnesses}
\subsection{Low-variable algebras}
Write $MO_\lambda$ for the OML of height two with $\lambda$ complementary pairs of nontrivial elements, where the height is the number of strict steps in a longest chain. Beran's classical free two-generator OML is isomorphic to $MO_2\times 2^4$, hence has 96 elements; see \cite[Thm.~4.5]{HW}. Here $2^4$ is the sixteen-element Boolean algebra. Harding proved $F_\omega\hookrightarrow F_3$ \cite[Thms.~6.3--6.4]{HardingFree}; in the OL variety Bruns proved the analogous embedding in the free two-generated OL \cite{BrunsFree}, as well as generation of the OL variety by its finite members and a free-word algorithm (Sec.~2 and Thm.~4.2). These statements have two different consequences. Low-variable calculations are finite for two OML variables; free three-variable syntax already contains an embedded copy of all finite-variable syntax. A fixed, effective list of term representatives for each finite number of embedded generators can be hard-coded when reducing a decision problem on that fixed alphabet. Nothing here gives a faithful lifting of arbitrary relations in an evaluation algebra.
\subsection{Undecidability and finite-height boundaries}
The recent preprint \cite[Thm.~1.1]{Hword} asserts recursive inseparability of all-OML identities and identities falsifiable in a finite OML of height exactly four, on a fixed alphabet of sixty variables. The statement is stronger than failure to decide all identities: even a total procedure accepting every valid identity in the whole variety and rejecting each member of this finite-countermodel class is excluded. Its proof uses a simultaneous translation of words in finite group presentations to OML identities, then diagonalizes against proposed decision machines. In the same paper, Proposition~11.2 exhibits a finite-valid equation with a height-four infinite countermodel. The formalization claim is reported in Appendix~B of the cited version; the three-variable consequence is derived separately using Harding's free-algebra theorem rather than asserted as part of the Lean verification. These results concern unconditional pure equations, not Hilbert-lattice validity.

If the inseparability theorem holds, it implies undecidability for every class of OMLs containing all finite height-four OMLs. It also rules out the finite embedding property (FEP): if every finite partial subalgebra had an operation-preserving injection into a finite OML, then collecting the finitely many subterm values of a failed equation would furnish a finite countermodel. Equational derivations and finite countermodels could then be enumerated in parallel, deciding validity. The finite-valid but unrestricted-invalid equation already gives a direct counterexample to that property by collecting its failing evaluation.

Corollary~11.3 of \cite{Hword} combines the sixty-variable result with the free embedding to assert undecidability on three variables and non-residual finiteness of $F_3$. The distinction is essential: finite validity in three variables is not thereby undecidable. A finite valuation of a sixty-generator subalgebra embedded inside $F_3$ need not extend to the latter. The natural restrictions remain genuinely distinct:
\begin{question}[Small-variable finite theory]\label{q:finite}
Determine whether $\Eq_3(\OML_{\mathrm{fin}})$ is decidable. Determine whether $\Eq_3(\{L:L\text{ finite OML of height }3\})$ is decidable.
\end{question}
A positive solution requires a total procedure, not mere enumeration of finite witnesses. A negative solution must keep the source reductions within the fixed variable count or the prescribed height. The known height-four claim does not provide those two restrictions simultaneously. The free-word problem for MOLs is also separate: the finite MOL case has additional projective constraints, and a nonmodular witness for an OML equation cannot function as a modular witness.
\subsection{An explicit free generating family and the geometric scaffold}
\label{s:scaffold}
The three-generator theorem deserves particular attention because its proof is a constructive combination of a modular geometric part and a nonmodular lattice extension, rather than a simple counting argument. Harding \cite{HardingFree} starts with the rational three-dimensional subspace lattice and three lines
\[
 a=[(1,0,0)],\qquad b=[(-1,-1,1)],\qquad c=[(0,1,0)].
\]
Here brackets mean linear span. The rational form is positive definite, so every subspace has an orthocomplement giving a MOL. Define the following lattice terms in three variables:
\[
 F=(b\vee(a'\wedge c'))\wedge(a\vee c),\qquad
 G=c\vee(b'\wedge c'),\qquad H=c\vee(a'\wedge c').
\]
Starting with $p_0=a'\wedge b'$, iterate the term
\[
 p_{n+1}=(((p_n\vee F)\wedge G)\vee a)\wedge H.
\]
In the rational plane model, $p_n=[(0,n+1,1)]$. The proof is coordinate arithmetic. One has $F=[(1,1,0)]$, $G=\{(x,y,z):x=z\}$ and $H=\{(x,y,z):x=0\}$. If $p_n$ is the indicated point, intersecting the plane it spans with $F$ and the plane $G$ gives $[(1,n+2,1)]$; joining to $a$ and intersecting $H$ gives the next point. The starting point is the simultaneous perpendicular to $a,b$. All the lines $p_n$ are distinct, nonperpendicular to each other, and for $n\ge1$ nonperpendicular to $c$. This is the first stage of Harding's proof (Definition~2.1 and Lemma~2.2), and already explains why the three-generator free OML cannot be finite.

The second stage is a specifically abstract construction. One adjoins a Boolean block with atoms $c,d,e$, and for each $n\ge1$ blocks with atoms $e,s_n,r_n$ and $p_n,q_n,r_n$. The old lattice and the additional Boolean blocks share the displayed atoms and their complements. The resulting scaffold permits one to name a sequence $q_n$ of new atoms by fixed terms in three generators $a,b,e$. In the intended lattice the relation $c=a'\wedge e'$ holds, and $q_n=p_n'\wedge(p_n\vee e)$. Thus the new sequence is attached to the rationally constructed sequence of $p_n$ by a fixed abstract pattern. This is not the assertion that its new atoms are rational subspaces of the original three-dimensional space. The gluing is proved to form an OML in the source article, whose sections~3--4 specify the needed noncoincidences and operations. It is exactly this extension step, beyond the original modular lattice, that is absent when one only imitates the proof in a fixed Hilbert lattice.

\begin{figure}[htbp]\centering
\setlength{\unitlength}{1mm}
\begin{picture}(100,39)
\put(8,33){\framebox(37,5){old rational lattice}}
\put(63,33){\framebox(29,5){$c,d,e$}}
\put(45,35.5){\line(1,0){18}}\put(51,37){$c$}
\put(8,14){\framebox(37,5){$p_n,q_n,r_n$}}
\put(63,14){\framebox(29,5){$e,s_n,r_n$}}
\put(27,19){\line(0,1){14}}\put(29,25){$p_n$}
\put(78,19){\line(0,1){14}}\put(80,25){$e$}
\put(45,16.5){\line(1,0){18}}\put(51,19){$r_n$}
\put(7,4){\makebox(86,5){Repeat the lower pair for $n\ge1$.}}
\end{picture}
\caption{One attachment in Harding's scaffold. Rectangles denote the old lattice or a Boolean block, and lines identify the indicated atom and associated complementary elements. This is an incidence schematic of the data, not a proof that arbitrary pastings are OMLs. The noncoincidence and order checks are in the source \cite[Secs.~3--4]{HardingFree}.}
\label{fig:scaffold}
\end{figure}

The final stage embeds each countable OML into a countable atomistic OML in which every element is a join of at most two atoms. Moreover the two atoms chosen for each non-atomic nonzero element can be made disjoint from the pair chosen for any other such element (Theorem~5.1 and Remark~5.6). Index its atoms so that selected pairs $q_{4n-3},q_{4n-1}$ join to the specified original generators. The scaffold attaches to this atomistic extension and gives a three-generated OML containing it (Theorem~6.1). Taking the original lattice to be $F_\omega$ and applying projectivity of free algebras lifts this embedded copy through the surjection $F_3\twoheadrightarrow A$ onto that constructed OML. Indeed if $i:F_\omega\hookrightarrow A$ and $q:F_3\twoheadrightarrow A$, freeness gives a homomorphism $j:F_\omega\to F_3$ lifting $i$; $qj=i$ immediately implies injectivity. This proof identifies where freeness, rather than countability alone, is essential.

Theorem~6.4 in \cite{HardingFree} gives an explicit sequence of free terms. If $p_n$ now denotes the recursively defined term in three variables, put
\[
 u_n=p_n(x,y,x'\wedge z'),\quad
 v_n=u_n'\wedge(u_n\vee z),\quad
 w_n=v_{4n-3}\vee v_{4n-1}.
\]
The $w_n$ freely generate an embedded $F_\omega$ in $F_3$. This supplies a genuinely effective substitution for the restriction of unrestricted-variable validity to three-variable validity: the equation in $n$ variables is mapped by substituting $w_1,\dots,w_n$. The implication back to validity follows from the freeness of their generated subalgebra. Note in contrast that the geometric sequence $p_n$ alone proves only infinitude. The term $w_n$ has been designed to encode arbitrary free algebra elements in its abstract extension. Its effectiveness does not require a decidable equality relation in the target.

There are three distinct transfer statements worth recording:
\begin{enumerate}
\item any countable OML admits an embedding into some three-generated OML;
\item the specific countably generated \emph{free} OML embeds into the three-generated free OML;
\item an arbitrary countable OML need not embed into the three-generated free OML, because the latter has a homomorphism to the two-element Boolean algebra and every bounded subalgebra inherits one.
\end{enumerate}
The third follows immediately even for $MO_2$. Thus the free theorem is not an unrestricted universality theorem for $F_3$ among countable OMLs. This would be a serious misreading when attempting to transfer a completion obstruction or construct an external commuting copy.

\subsection{Computability and the finite-model distinction}
A free word problem, a uniform word problem with premises, finite validity, and a diagram embedding problem use different quantifiers. It is helpful to spell them out. If $E$ is a finite set of equations, $s=t$ a conclusion, and $\mathcal K$ a class of OMLs, their forms are
\begin{align*}
&\forall L\in\mathcal K\ \forall\bar a\ (s^L(\bar a)=t^L(\bar a)),\\
&\forall L\in\mathcal K\ \forall\bar a\ (E^L(\bar a)\Rightarrow s^L(\bar a)=t^L(\bar a)),\\
&\forall L\in\mathcal K_{\rm fin}\ \forall\bar a\ (s^L(\bar a)=t^L(\bar a)),\\
&\exists L\in\mathcal K\ \exists\bar a\ (E^L(\bar a)\ \land\ \bigwedge_{(i,j)\in D}a_i\ne a_j).
\end{align*}
The last expression is a finite-diagram realizability question, with $D$ the pairs which must remain distinct. Removing its inequalities changes the problem to satisfiability of the equation diagram, potentially introducing the one-element algebra as a trivial model. Restricting to nontrivial algebras may instead introduce a noninjective map killing all specified proper elements. This is why the reduction of an embedding problem to a satisfiability problem must include an explicit reflection or inequation argument.

Let $V=\OML$ and $V_f=\mathrm{HSP}(V_{\rm fin})$. The following implications are elementary but important:
\begin{itemize}[label=$\bullet$]
\item finite embedding property implies $V_f=V$;
\item $V_f=V$ implies residual finiteness of the free algebra on any set of generators;
\item residual finiteness of every finitely generated free algebra implies $V_f=V$;
\item $V_f=V$, together with finite recursive axioms for $V$, implies decidability of its equational theory.
\end{itemize}
For the first implication collect the finite set of subterm values of a nonidentity witness, preserving just the operations actually used. A finite partial operation embedding transports the witness to a finite OML. The second follows by applying finite separation to any pair of distinct terms. The third uses the universal property of the free algebra. For the last, the valid equations are recursively enumerable from the finite axioms and an equality calculus; the invalid equations are recursively enumerable by an exhaustive search of finite operation tables and assignments. Interleaving these enumerations gives a total decision procedure.

The converses involving the finite embedding property are not asserted. Point separation of free terms in finite algebras does not imply preservation of an arbitrary finite operation diagram in another algebra because that diagram may impose extra equations not valid in the free source. Nor does undecidability of a theory with premises imply failure of the finite embedding property for the pure equational theory unless the premises and the finite diagram are handled explicitly. These are straightforward logical facts, but they prevent conflating several historically distinct undecidability results.

For the recent claim in \cite{Hword}, the finite-height-four invalid set and the all-OML valid set are disjoint recursively enumerable sets, and the theorem asserts that they are recursively inseparable. If that claim is correct, a decision procedure for finite OML validity on the stated sixty-variable alphabet would separate the two sets, as would a decision procedure for all-OML validity. The explicit three-variable substitution reduces the latter word problem to the ternary one. However it need not reduce the former: validity in a finite subalgebra may not extend to the scaffold's full target, and the free embedding into $F_3$ realizes its images via an infinite construction. Equally, non-residual-finiteness of $F_3$ ensures that at least one pair of terms cannot be separated in any finite OML, but does not by itself show that all such inseparable pairs form an undecidable set.

\begin{question}[Finite-validity classification by height and arity]\label{q:heightarity}
For integers $h,n\ge2$, let $T_{h,n}$ consist of equations in at most $n$ variables true in all finite OMLs of height at most $h$. Determine the pairs $(h,n)$ for which $T_{h,n}$ is decidable, and separately those for which it coincides with the restriction of unrestricted OML validity to $n$ variables.
\end{question}
Here exact height and height at most must not be interchanged in a claimed bound. For $n\le2$ every equation has only finitely many possibilities in the free two-generator algebra, so each fixed $T_{h,n}$ is decidable (even without knowing an effective method uniform in $h$). More constructively one can list the quotients of that finite algebra and determine which have height at most $h$; each of those quotients is itself an admissible finite model. For $h=2$ a nontrivial model is Boolean or a height-two horizontal sum of four-element blocks. Its $n$-generated subalgebra is determined by the number of distinct complementary pairs chosen, at most $n$. Thus one can construct a uniform decision procedure by evaluating in $MO_m$ for $m\le n$ and the Boolean two-element algebra. For the height-four row at $n\ge60$, the cited inseparability claim would give a negative answer, since all its finite countermodels belong to the class of height at most four. The unresolved region includes the ternary finite-height-three and height-unrestricted finite theories if no separate audited result is available. A useful resolution must give an algorithm or a reduction preserving both bounds; increasing $h$ or $n$ to reach an existing theorem would not resolve that region.

An effective negative proof for all finite OMLs may have a finite-model undecidability consequence without producing an equation separating the finite and infinite theories, and conversely a single finite-valid equation with an infinite countermodel separates the theories but does not yield a complexity lower bound. These are different types of structural information. A survey of the free-word problem should report both rather than collapse them into an undifferentiated measure of progress.

\begin{table}[htbp]\centering\small
\begin{tabular}{p{.28\linewidth}p{.19\linewidth}p{.37\linewidth}}
\toprule
Model family (finite) & Arity & Current boundary\\\midrule
Any fixed height bound & $\le2$ & Decidable by finite $F_2$ quotient enumeration.\\
Height at most two & arbitrary & Decidable by bounded generated block count.\\
Height exactly or at most three & $3$ & Not settled by the sixty-variable height-four claim.\\
Height exactly or at most four & $\ge60$ & Undecidability follows if the cited recursive-inseparability claim is correct.\\
Unrestricted finite models & $3$ & Separate question; free three-variable substitution alone does not transfer finite witnesses.\\
Unrestricted OMLs (not finite-only) & $3$ & Undecidability and non-residual finiteness claimed in \cite[Cor.~11.3]{Hword}.\\\bottomrule
\end{tabular}
\caption{Decision bounds: rows specify both the input alphabet and model class. A manuscript claim is not elevated to independent verification.}
\label{tab:decision}
\end{table}

\section{Finite subalgebras and centralizers of free algebras}
\label{s:freefinite}
\subsection{Finite support and the character obstruction}
Every element of a free algebra has finite generator support. An important consequence reduces the finite-subalgebra part of Problem~4 to a single ambient rank.
\begin{proposition}\label{p:finitefree}
A finite OML embeds as a bounded subalgebra into some free OML if and only if it embeds into $F_3$.
\end{proposition}
\begin{proof}
For one direction, take a finite family of supports of the images. Their union is finite, and the corresponding free subalgebra is a copy of $F_n$ for some finite $n$: the inclusion of generators is split by mapping unused generators to zero. Include $F_n$ in $F_\omega$ and apply Harding's embedding. The converse is immediate.\end{proof}
A bounded Boolean character means a homomorphism to the two-element Boolean algebra $2$. Each free OML has many such maps obtained by evaluating generators at zero or one.
\begin{proposition}\label{p:character}
Every bounded subalgebra of a nontrivial free OML has a Boolean character. In particular, a non-Boolean simple OML cannot embed as a bounded subalgebra of any free OML.
\end{proposition}
\begin{proof}
Restrict a Boolean evaluation to the subalgebra. For a simple source the resulting homomorphism has a proper kernel, since its two bounds have distinct images. Its kernel must be equality. Thus the source must embed into $2$, impossible for a non-Boolean simple algebra.\end{proof}
This necessary condition is not claimed sufficient. It excludes $MO_k$ for every $k\ge2$ as a bounded free subalgebra, even though intervals in a free OML may contain bounded copies relative to their own tops. Every finite Boolean algebra does embed in a free OML. For $m$ atoms, put $d_0=1$ and recursively define $b_i=d_{i-1}\wedge x_i$, $d_i=d_{i-1}\wedge b_i'$, for $1\le i<m$, where the $x_i$ are distinct free generators; put $b_m=d_{m-1}$. Orthomodularity gives $d_{i-1}=b_i\vee d_i$ with orthogonal summands. Each $b_i$ is nonzero by the Boolean evaluation which assigns $x_j=0$ for $j<i$ and $x_i=1$ (for the final piece take all $x_j=0$). Hence the $m$ nonzero orthogonal pieces sum to one and generate the requisite Boolean subalgebra. This argument uses relative complement in the corner, not unrestricted distributivity.

\begin{question}[Finite subalgebra classification]\label{q:class}
Which finite OMLs embed boundedly into $F_3$? Can embeddability be characterized by effective structural invariants of their operation tables, or shown undecidable?
\end{question}
Propositions~\ref{p:finitefree}--\ref{p:character} give a single universal target and an obstruction. A complete classification should explain which Boolean-character-admitting lattices occur, including potential non-Boolean nonsimple ones. A term assignment satisfying the table equations in some arbitrary OML proves only satisfiability, not realization in the free lattice: its equations must be universal and its disequalities must survive in the free algebra. The undecidable free-word result is precisely why an enumeration of all finite term charts is not a decision procedure.
\subsection{Relative intervals, automorphisms and congruences}
For two free generators, define the commutator
\[
 c(x,y)=(x\wedge y)\vee(x\wedge y')\vee(x'\wedge y)\vee(x'\wedge y').
\]
The complementary corner $[0,c(x,y)']$ contains the bounded $MO_2$ relative to that top, by the classical two-generator structure. Thus it has no Boolean character, even in a larger free algebra. In particular not every nonzero interval in an infinite-rank free OML is isomorphic to the free OML or admits a bounded homomorphic retraction onto it. This is a direct illustrative use of the character test, and not a claim about all intervals containing free sublattices.

Harding and Navara recover OMLs from their Boolean-subalgebra posets \cite{HN}, with further reconstruction methods for orthoalgebras in \cite{HHLN}. This motivates a local-to-global question on automorphisms. If $B\le F_\kappa$ is finite Boolean, fixing $B$ pointwise gives automorphisms of its centralizer of product form $\prod_i\alpha_i$ on its corners. Which such maps extend to $F_\kappa$? The known global reconstruction applies to the entire Boolean-subalgebra poset, not the centralizer alone. Necessary conditions involve compatibility with external elements; a useful characterization should be invariant under term presentation and distinguish local from extendible maps. The analogous congruence-extension problem asks, for $Q\cong MO_2$ and $L\le\Cent_N(Q)$, whether every proper congruence of $L$ extends to $\langle L,Q\rangle$ with equality restriction on $Q$. A proper quotient that collapses the external action gives no solution. The two questions matter because they seek control of the information lost in a proposed faithful extension.
\subsection{A positive non-Boolean finite family and the remaining classification issue}
The condition of Proposition~\ref{p:character} rules out finite simple non-Boolean OMLs but admits finite direct products with Boolean factors. There is a nontrivial class of known such subalgebras. Write $F_2=MO_2\times B_{16}$ in accordance with the two-generator decomposition, where $B_{16}$ has four atoms. For $1\le m\le4$, the Boolean algebra with $m$ atoms embeds into $B_{16}$ by partitioning those four atoms into $m$ cells. Hence each $MO_2\times B_{2^m}$ embeds boundedly into $F_2$, and therefore into $F_3$. In particular, $MO_2\times2$ passes the character test and is actually realized, whereas the factor $MO_2$ itself fails it. This is an explicit contrast between a non-Boolean simple algebra and a finite algebra containing that algebra as a nontrivial factor.

For a finite OML the existence of a Boolean character is equivalent to the existence of a two-element direct factor. Indeed let $f:L\to2$ be a character. Its kernel ideal $I=f^{-1}(0)$ has a maximum $e$ since it is finite and closed under joins. For $x\in L$, if $f(x)=0$ then $x\le e$, and if $f(x)=1$ then $x'\le e$, so $e'\le x$. Thus $e'$ is an atom, since every nonzero element below it has image one and contains it. Also every $x$ is either below $e$ or above $e'$ and hence commutes with $e$. It follows that $e$ is central and the central decomposition gives $L\cong[0,e]\times2$. Conversely such a product has the projection character. This supplies a structural criterion for the necessary condition, not a sufficiency result for free embeddability. The proof relies on finiteness, which ensures a largest element of the kernel ideal, and cannot be applied to arbitrary Boolean characters on infinite algebras.

Thus Problem~\ref{q:class} can first be reformulated as a meaningful classification of finite OMLs with at least one Boolean factor. The product test shows that attaching a Boolean factor removes a basic quotient obstruction but does not produce a universal term embedding. A complete answer would either construct explicit universally valid presentations of all such products inside the free algebra or isolate an additional obstruction not already equivalent to the existence of a character. The stronger statement that a finite algebra embeds as a relative interval in a free algebra should be treated independently: its bounds are those of the interval, so a restriction of a Boolean valuation can send that top and its bottom to the same value, invalidating the argument above.

\subsection{The complementary-pair ambiguity in free ortholattices}
The free-OL question within Harding--Wang Problem~4 is not settled by any result on free OMLs. Assume an element $b$ is a lattice complement of $a$, so $a\wedge b=0$ and $a\vee b=1$. The two candidates $a'\vee b$ and $a'\wedge b$ are automatically, respectively, a join complement and a meet complement: monotonicity gives
\[
 a\vee(a'\vee b)=1,\quad a\wedge(a'\wedge b)=0.
\]
What is at issue is whether the other equations hold. In an OML, arbitrary lattice complementation is not the same as orthocomplementation, and even in the plane $MO_2$ two different proper atoms can be lattice complements without being orthocomplements. For two distinct atoms $a,b$ with $b\ne a'$, $a'\vee b=1$ and $a'\wedge b=0$; hence both candidates fail to be complements of $a$. This shows that the statement is false in the OML variety with a premise. It does not refute the statement restricted to the particular free OL: the valuations $a,b$ must be of terms whose complement equations are already valid in the free algebra (equivalently universally as equations in the free generators). A counterexample in an arbitrary model cannot supply such terms by itself.

A useful positive statement here must classify pairs of actual complementary terms in the free OL and deduce the remaining two equations. A negative statement must exhibit terms with both complement equations universally valid and at least one failure of the proposed additional equations. The problem is decidable for a specified pair because the free OL word problem is decidable, but searching all pairs is only a semidecision procedure for finding a counterexample. Proving the universal closure of the set of complementary terms is a different task from testing finitely many candidates. This is an example where universal-algebraic formulation can make a question look deceptively similar to a quasiidentity of the variety, although its actual quantifiers are not equivalent.

\subsection{Finite block covers and projective presentations}
An important finiteness result is Bruns' theorem \cite{BrunsFin}: if an OML is finitely generated and has only finitely many blocks, then it is finite. Neither condition by itself is enough. In particular, the second condition holds of an arbitrary Boolean algebra, regardless of its cardinality. The proof is not a count of the Boolean blocks of the generating set. Bruns first factors the algebra into a Boolean part and directly irreducible factors, then treats proper unions of blocks by introducing a finite central basis for each relevant block union. He proves that their generated pieces cover the original lattice (his Theorem~2); induction on the number of blocks then proves finiteness. This method depends on the actual finite number of ambient blocks, not merely a finite number of generators or the finite height of a diagram.

Navara \cite[Sections~2--4]{NavaraF2} uses the explicit product of the six-element $MO_2$ and the sixteen-element Boolean algebra to normalize two-variable expressions. Each expression determines a pair consisting of a Boolean truth-table column and a value in $MO_2$. Therefore two binary terms are equal in all OMLs exactly when those coordinates agree. The method recovers, for instance, that the Sasaki projections $(a'\vee b)\wedge a$ and $(b'\vee a)\wedge b$ have a common complement (Theorem~3.2). The method extends to more variables if every pair of generators except possibly $a,b$ is compatible: the extra generators $c_1,\ldots,c_n$ are central in the generated OML. In the free algebra subject to those compatibility equations, each literal cut $d=\bigwedge c_i^{\epsilon_i}$ isolates one free copy of $F_2$, and all cuts together realize the product $F_2^{2^n}$. One can verify the free universal property in both directions by substituting the chosen Boolean values for $c_i$ in each factor. Thus this is a finite presentation with an explicit normal form for a specified compatibility graph. It is not a normal form for a free OML on three unrestricted generators and cannot be used to assume existence of a faithful external non-Boolean centralizer action.

There is an additional classical obstruction to free subalgebra classification. Matou\v{s}ek \cite[Proposition~1.1 and Corollary~1.2]{MatNC} studies the quasivariety
\[
 \mathcal{NC}=\{L:\ c(x,y)=0\Longrightarrow 0=1\},
\]
where $c$ is the lower commutator (rather than its orthocomplement). Every free OML belongs to $\mathcal{NC}$: its reflection into Boolean algebras is itself a free Boolean algebra, and any equation $c(x,y)=0$ would collapse that reflection because the image of this commutator in a Boolean algebra is one. The class is not closed under homomorphic images since $F_2$ has a quotient $MO_2$ with two elements of commutator zero. For real Hilbert spaces his Theorem~1.4 characterizes membership: a nonzero $H$ has $\mathcal L(H)\in\mathcal{NC}$ precisely when $H$ has finite odd dimension. In odd dimension choose complements if necessary so that both given subspaces have dimensions exceeding half the dimension of the space; their intersection is nonzero. In even dimension a coordinate subspace and its diagonal in the orthogonal sum with a second copy have all four intersections zero. The latter construction also works for arbitrary infinite-dimensional Hilbert space by splitting an orthonormal basis into pairs. Notice that $\mathcal L(\mathbb R^3)$ is in $\mathcal{NC}$ yet has no Boolean homomorphism to two elements because it is simple and non-Boolean. Hence the character test above is stronger than this particular binary commutator condition.

Motivated by model constructions, one can ask:
\begin{question}[Finite presentations respecting a compatibility graph]
Given a finite graph $G$, let $F_G$ be the OML freely generated by its vertices with pairwise compatibility equations along its edges. Classify the graphs for which $F_G$ is finite, and determine which graphs admit a decidable relative word problem.
\end{question}
The complete graph gives a Boolean free algebra, whereas the graph lacking one edge gives the product just described. An independent triple of vertices already has a free $F_3$ retract by setting all other generators to zero, so the recent three-variable undecidability claim, when verified, applies to that family. The graph separating these regimes is of interest because it encodes an algebraic compatibility restriction, not just an upper bound on arity. A general answer requires proving conservative maps or normal forms for the actual presented algebra; bounding a single semantic family would not answer it.

\subsection{Finite-height control, central congruences, and presentations}
The two 1982 papers of Bruns--Greechie \cite{BGfiniteness,BGcover} sharpen the finite-block phenomenon. For $A_n=$ having at most $n$ blocks and $C_n=$ having at most $n$ different element centralizers, the first paper proves uniform implications: $A_n$ implies $C_{2^n-1}$, while the reverse admits a factorial bound. Centralizers are determined by the families of blocks containing an element; elements with equal centralizer can be placed in a common block. An OML covered by finitely many blocks need not trivially have only finitely many maximal Boolean subalgebras. Their second paper proves that the number of all blocks is uniformly bounded by a function of the number in a finite cover, using irredundant Boolean subalgebra covers and product-factor induction. Thus finite generation plus the proved block finiteness criterion in this section gives genuine finite cardinality; a uniform bound on height alone does not.

The free-presentation result of Bruns--Kalmbach \cite[Secs.~1--3]{BKfree} is also helpful here. Splitting by the commutator of a finite generating tuple gives a Boolean factor and a tightly generated remaining factor. A free presentation with three poset generators is not always a free algebra on three independent generators: for two points below a common third the finite answer has 192 elements, whereas the three-point poset with only one comparison yields an infinite chain. The one-point extension construction in their proof makes explicit which order relations are preserved. This distinction is important when using bounded presentations to test embeddings or the free word problem.

Bruns--Roddy \cite[Prop.~3.1, Thms.~4.3,5.5]{BRproj} prove a projectivity criterion: a bounded OML is projective exactly when it is sectionally projective and admits a Boolean character. Countable Boolean algebras are projective (Lemma~2.1), while finite members of varieties generated by bounded-height algebras satisfy sectional projectivity in the stated variety. By contrast, $MO_3$ is not sectionally projective in the variety of all MOLs. The distinction is substantial: a surjection onto a finite OML is a map to be split, whereas embedding in a free OML merely requires some injection. An algebra without Boolean character cannot be a bounded subalgebra of any free OML regardless of its sectional behavior. The finite bounded-character condition in Proposition~\ref{p:character} therefore supplies a necessary obstruction, not a substitute for either the projectivity theorem or a sufficient classification.

Within the auxiliary modular variety $D_n$ of $n$-distributive modular ortholattices, Herrmann--Micol--Roddy \cite[Thms.~1--2]{HMR} show that every finitely presented algebra possessing a spanning $n$-frame is a direct factor of a free algebra on the same number of generators, and that the three-generated free $D_n$ algebra has an undecidable word problem for $n\ge14$. Subdirectly irreducible factors of $D_n$ have height at most $n$. A spanning frame forces a term discriminator on those factors: the authors first construct a frame-dependent term detecting whether an element is zero, inducting on frame dimension. A finite relation set is then represented by a central element detecting its violation, so quotienting by its relations selects the complementary central interval. The construction uses maximal spanning frame dimension; unconstrained $n$ does not supply the same discriminator for every MOL. Roddy's earlier three-generator finitely presented MOL \cite[Sec.~3.3]{Roddy} encodes a fixed group word problem through a skew-field extension and a Hermitian frame. This is undecidability of a particular presentation, not of the free all-MOL algebra. The subsequent $D_n$ theorem is an important bridge but still not an unrestricted free-MOL theorem.

The relationship to representation is formulated in Herrmann--Roddy \cite[Thm.~1.1]{HRproatomic}. A MOL is proatomic, that is, belongs to the variety generated by finite-dimensional MOLs, precisely when it embeds in an atomic MOL, equivalently when it admits the designated anisotropic orthogeometric representation. A geometric representation can be constructed using an ambient atomic structure and a neutral ideal; the relation to finite-dimensional models does not require a finite underlying algebra. The authors asked whether all MOLs are proatomic. Herrmann--Niemann \cite[Cor.~6.3--6.4]{HNregular} relate subdirect representations of regular involutive rings to representability of their projection lattices: skew frames recover linear multiplication, orthogonal semiframes link involution with adjunction, and an ultrapower construction transports the representation from a lattice to the ring. This is another specialized embedding method over general division rings, not a blanket classical Hilbert representation.

A recent preprint by Sun \cite[Thms.~1.1,1.3--1.4]{SunMOL} purports to address both three-variable MOL word decidability and proatomicity. It claims a many-one equivalence of the $k$-variable equational theory of MOLs ($k\ge3$) with rational polynomial feasibility (a logically precise version of Hilbert's tenth problem over $\mathbb Q$), and an explicit height bound in terms of syntax. It proposes a descent for isotropic vectors of Hermitian pencils via constant-basis transformations; a block-matrix construction and noncommutative rank are used in the descent, and quadratic systems are encoded using a three-variable frame and Gram-type tests. The claimed arithmetical completeness depends on the very recent arithmetic preprint of Bhargava--Burungale \cite[Thm.~A, Cor.~1.2]{BB26}. Neither the full new mathematical reductions nor the arithmetic preprint are independently certified here. This is not a claim that the present survey solves Problem~5. It is a distinct, clearly identified literature claim to audit; the $D_n$ and finitely presented results remain independent benchmarks. Finite-dimensional classical Hilbert lattices instead have a decidable common equational theory: Herrmann \cite[Thm.~20]{HerrmannComplex} gives polynomial-time equivalence of refutability in that class to real polynomial feasibility, via retractive orthonormal frames and spectral representations, and finite-dimensional bounds for witnesses. Rational anisotropic geometry, real finite-dimensional geometry, and unrestricted OML require different witnesses.

\subsection{Decomposition and symmetry beyond the finite Boolean factor}
A broader structural mechanism is described by Beran \cite[Thms.~1--2]{BeranRef}: projective intervals distinguished as alleles generate reflection and coreflection congruences on relatively complemented lattices. For a relatively complemented ortholattice, the reflection is orthomodular exactly when the original is. The decomposition into the two quotients holds under a finite maximal-chain condition (or the specified interval chain conditions): finite chains are partitioned into steps belonging to one of the two congruences, so the congruences jointly separate and cover the algebra. This is neither a completion nor an unrestricted product decomposition. Freytes \cite[Sec.~3, Prop.~4.2]{FreytesCBS} studies a Cantor--Bernstein principle for algebras whose central elements determine factor congruences. For $\sigma$-complete OMLs countable joins of central elements remain central, enabling a central partition argument to recover an isomorphism in the corresponding central-interval setting. De Simone--Navara--Pt\'ak \cite{DNPint} separately construct $\sigma$-complete OMLs failing noncentral interval homogeneity while proving central interval homogeneity for all $\sigma$-complete OMLs. It is inappropriate to infer the same theorem for two arbitrary mutually embedded OMLs.

Quantifier operations can also detect the role of the center. Janowitz \cite[Thm.~7,14--15]{JanowitzQ} classifies the quantifiers of atomic OMLs with complete centers using central cuts and shows for Hilbert spaces that the relevant universal modular-pair condition on a fixed subspace holds exactly when the subspace or its orthogonal complement is finite-dimensional. The latter proof uses a nonclosed sum/graph in the infinite/infinite case; the finite-codimension alternative follows from ordinary finite-dimensional correction. In a different direction Randall--Janowitz--Foulis \cite[Thm.~12]{RJFhom} characterize specified minimally indexed complete homogeneous OMLs in terms of standard free orthogonality monoids; word cuts produce orthogonal pieces and their joins give the decomposition. The geometric automorphism realization of Greechie \cite{GreechieAut} produces every finite group as the polarity-preserving collineation group of an orthocomplemented non-Desarguesian projective plane. This does not assert that the plane is finite. Together these results show that symmetry and decomposition classification require the exact structural hypotheses, and neither the automorphism group nor the center is a sufficient invariant of arbitrary OMLs.

The semigroup viewpoint predates the modern categorical formulations. Foulis \cite{FoulisMod,FoulisGeom} analyzes conditions under which the closed projections of a Baer $*$-semigroup are modular and conditions under which orthomodular geometries can be coordinatized by such semigroups: regularity and range closure are not automatic in arbitrary OMLs. Adams \cite{AdamsFoulis} studies equational classes of these semigroups and of their corresponding OMLs. The correspondence requires distinguishing the closed projection lattice from arbitrary semigroup elements; a semigroup presentation can carry more information than the lattice of projections. It cannot turn a fixed finite-height representation into a theorem for the full variety without an appropriate representation hypothesis.

\section{Uncountable Boolean subalgebras}
\subsection{A finite-parameter reformulation}
An uncountable free rank is necessary: finitary terms on a countable alphabet form a countable set. A more precise connection with equational theory comes from the classical finite-set $\Delta$-system lemma. We provide the argument explicitly; it does not assume a theorem about reduction to three parameters. The relation $\Cent$ is expressed by a single identity, so universal compatibility of terms is an equational condition.
\begin{theorem}[Moving-polynomial criterion]\label{t:moving}
The following are equivalent in ZFC.
\begin{enumerate}[label=(\roman*)]
\item Some free OML has an uncountable Boolean subalgebra.
\item For some finite tuple of parameters $\bar a$, there is a term $t(\bar a;x)$ such that
\[
 \OML\models t(\bar a;x)\Cent t(\bar a;y),\qquad
 \OML\not\models t(\bar a;x)=t(\bar a;y).
\]
\end{enumerate}
\end{theorem}
\begin{proof}
If (ii) holds, select distinct free generators for $\bar a$ and uncountably many distinct generators $x_\xi$ outside that tuple. The values $t(\bar a;x_\xi)$ commute in pairs; any two are distinct since identifying them in the free lattice would prove the forbidden identity. A pairwise compatible subset generates a Boolean algebra: each finite subfamily lies in a Boolean block. Hence the resulting Boolean algebra is uncountable.

Conversely, let distinct elements of an uncountable Boolean subalgebra of $F_\kappa$ be represented by finite terms, and choose a finite support for each. There are only countably many values with any particular finite support. After selecting uncountably many distinct supports, apply the $\Delta$-system lemma to obtain a common finite root and pairwise disjoint petals. Thin further so the petal size is fixed and the same term shape (including the ordering of positions in the root and petals) represents each element. Thus a single term $s(\bar a;\bar x)$ evaluated on disjoint tuples realizes the uncountable family. Compatibility of two values with disjoint petals is now an identity by freeness; distinctness implies the equality is not an identity. The tuple of moving variables can be reduced to one: replace the coordinates of $\bar x$ by those of a disjoint tuple $\bar y$ one at a time. If every one-coordinate replacement were a universal identity, transitivity would give equality of the full tuple replacement, contrary to distinctness. Select a nontrivial coordinate and treat the other moving coordinates as additional common parameters. Substituting the same extra parameters into both sides of the compatibility identity yields (ii).
\end{proof}
The finite-parameter result can be sharpened to at most three fixed variables, as proved in the recent preprint \cite[Thm.~2.1]{Hmoving}. Indeed, for a term with $q$ fixed places and two independent moving inputs, the inclusion $F_{q+2}\hookrightarrow F_\omega$ is split by a retraction. Harding's embedding $F_\omega\hookrightarrow F_3$ represents the fixed parameters and both moving inputs by terms in three free generators. Substitute the resulting three-variable terms only in the parameter places, keeping the new moving place free. Universal compatibility is preserved by substitution. If the substituted polynomial were independent of its moving input, substituting the two represented inputs would identify the two distinct values in the embedded subalgebra, contradicting faithfulness. The cited theorem also states the equivalent existence of a free Boolean subalgebra on $\kappa$ generators in every free OML of infinite rank $\kappa$. These are precise reductions, not the existence of a moving term. Theorem~\ref{t:moving} is an elementary explanatory argument here, with no priority claim. A term that is constantly zero on every model does not witness existence; neither does compatibility under side conditions.
\subsection{A separating class of external-centralizer models}
Let $\mathcal C$ be the class of $\Cent_N(Q)$ where $N\in\OML$ and $Q\le N$ is a bounded copy of $MO_2$. Set $\mathcal V_c=\mathrm{HSP}(\mathcal C)$, using the standard variety closure under homomorphic images, subalgebras and products. Take $U_3$ to be the presented OML with generators $a_1,a_2,a_3,p,r$, relations $a_i\Cent p$, $a_i\Cent r$, and the four mixed-meet relations making $p,p',r,r'$ the four nonzero proper elements of a bounded $MO_2$. More explicitly, every meet between a member of $\{p,p'\}$ and a member of $\{r,r'\}$ is zero, and hence the corresponding joins equal one by complements. This presentation is nontrivial: choose all $a_i=0$ in $MO_2$, with $p,r$ representatives of distinct complementary pairs. Thus the external copy in $U_3$ is genuinely $MO_2$.
\begin{proposition}[Separation and faithful extensions]\label{p:extension}
The following three conditions are equivalent.
\begin{enumerate}[label=(\alph*)]
\item $\mathcal V_c=\OML$.
\item For every distinct pair of three-variable free terms there is a separating valuation in an external-centralizer model.
\item The canonical map $F_3\to U_3$ is injective.
\end{enumerate}
\end{proposition}
\begin{proof}
If (a) holds, an equation not valid in $\OML$ must fail in some member of $\mathcal C$, since identities persist under HSP. This is (b). Such a separating valuation provides a homomorphism out of $U_3$ by the presentation, so the corresponding pair of free terms remains distinct in $U_3$. Thus (b) implies (c). If (c) holds, the image of $F_3$ is contained in the centralizer of the external $MO_2$ in $U_3$: compatibility with both generators supplies compatibility with their entire generated subalgebra. By Harding's theorem, every finite-variable free distinction appears in $F_3$. Applying the faithful embedding into that centralizer shows that each identity failing in $\OML$ fails in $\mathcal C$. Birkhoff's variety theorem now gives (a).
\end{proof}
In particular, it suffices to produce external extensions for every three-generated subdirectly irreducible OML, by the subdirect representation theorem applied to the free algebra. The proposition does not assert that every OML admits one such extension. This is a stringent enough distinction to guide finite experiments: a failure of a single equation in one centralizer gives no conclusion about separation of all identities. A construction uniform over a truly separating class does.

Hilbert lattices provide a useful control. If $K$ is a nonzero Hilbert space, $p=K\oplus0$ and $r=\{(u,u):u\in K\}$ generate a bounded $MO_2$ in $\mathcal L(K\oplus K)$, with complement of $r$ the antidiagonal. The map $X\mapsto X\oplus X$ is a faithful bounded lattice embedding into their common centralizer. It preserves the closed sum and orthocomplement because both factors are the same. This example cannot establish (a), because Hilbert models satisfy additional equations. Furthermore centralizers of arbitrary OMLs need not admit linear cancellation on mixed elements. A modular identity on the surrounding lattice therefore cannot be used as a universal nonmodular construction rule.
\begin{question}[External extension]
Construct external-centralizer extensions for a separating family as in Proposition~\ref{p:extension}, or exhibit a non-OML identity valid throughout $\mathcal C$. The first alternative supplies a negative answer to the uncountable Boolean question by the rigidity implication below; the second does not by itself establish existence of a moving term.
\end{question}
A proof of the extension problem which covers all three-generated free distinctions is substantive; a construction only for a predetermined finite diagram is not. The rigidity implication in \cite[Thm.~9.1]{Hmoving} supplies the precise link: a universally compatible moving polynomial is constant on each external-centralizer model. To see this, let distinct compatible outputs $A,B$ at fixed parameters belong to $\Cent_N(Q)$, and after exchanging them if needed choose $d=A\wedge B'\ne0$. For either of two incompatible atoms $u=p,r\in Q$, mix the two input valuations by their $u,u'$ slices. The parameter tuple is compatible with $u$, so the output on this mixed tuple is $(A\wedge u)\vee(B\wedge u')$. The two mixed outputs must be compatible by the universal identity. Both commute with $d$, and the homomorphism from its centralizer to the relative interval $[0,d]$ sends these outputs to $d\wedge p$ and $d\wedge r$. Its restriction to $Q$ is a bounded nontrivial homomorphism, hence injective since $MO_2$ is simple. This contradicts the incompatibility of $p,r$, reflected by injectivity. Consequently constancy holds throughout $\mathcal V_c$ as an equation. If Proposition~\ref{p:extension}(a) holds, all universally compatible moving polynomials are constant in OMLs, giving a negative answer by Theorem~\ref{t:moving}. The converse is not established: a proper subvariety $\mathcal V_c$ does not by itself yield a universally compatible moving-dependent polynomial. This is why the bounded free extension and Boolean-cardinality problems should be treated together but not identified. The pushout formulation in \cite[Thm.~10.1]{Hmoving} reduces injectivity to the Boolean-marginal map $B_8\amalg B_4\to Q^3\amalg_Q Q^2$ with diagonal control embeddings; injectivity of the arms is insufficient, and the marginal map is still open.
\subsection{When an external commuting copy can be constructed}
We give a model calculation clarifying the strength of the external-extension problem. Suppose $Q=MO_2$ is a bounded subalgebra in $N$. If $x\in\Cent_N(Q)$, then its restrictions below $p$ and $p'$ recover it as an orthogonal sum. Likewise the restrictions below $r$ and $r'$ recover it. For a general $x$ there is no simultaneous Boolean decomposition into four joint intersections of $p,p',r,r'$, because every cross intersection is zero and $p$ and $r$ are not compatible. Applying Foulis--Holland separately on each axis is legitimate; applying it to the noncommuting axes themselves would destroy the nontrivial input. In a Hilbert model $N=\mathcal L(K\oplus K)$, an equality of the diagonal graphs supplies transport between the two coordinate intervals; an arbitrary OML need not have such linear graph elements.

The direct-product attempt $N=M\times MO_2$ illustrates a still more elementary obstruction: a bounded embedded $Q$ must project homomorphically into both factors. Since $Q$ is simple, each projection is injective into any nontrivial factor. Consequently, if $M$ has no bounded copy of $MO_2$ (for instance because it admits a Boolean character), the construction cannot even produce the required external $Q$. Taking the copy $\{0\}\times MO_2$ would avoid this issue but fails to preserve the unit and therefore is not the required bounded external algebra. On the other hand, if $M$ already admits a suitable commuting copy, the product does not provide a new separation argument. Thus a direct product with an external factor is quite different from the diagonal action in a genuinely mixed algebra.

A faithful map $i_3:F_3\to U_3$ can be characterized through a separating family without requiring functoriality on all OMLs. For each pair of distinct free terms $s,t$ choose a witness in a quotient of $F_3$ which admits an external extension; then all those term pairs are separated and taking their product of witnesses gives a faithful map into one product centralizer. More explicitly, if $N_j$ carry bounded copies $Q_j$ with common chosen labels, their coordinatewise diagonal copy of $MO_2$ is a bounded subalgebra of the product, and its centralizer equals the product of the coordinate centralizers. Indeed the compatibility test is an equation computed coordinatewise. This observation justifies using many distinct model constructions as a separation family, while also explaining why a product of models satisfying an extra identity cannot break that identity.

There are several possible strategies of different logical strength.
\begin{enumerate}
\item Construct a functorial extension $N(M)$ carrying bounded $Q$ for every $M$ in a separating family, with $M\hookrightarrow\Cent_{N(M)}(Q)$. This gives the required term separation.
\item Construct only one extension of $F_3$, taking care that every original inequality survives the added order and join operations. This is equally sufficient and may avoid extension over all quotient models.
\item Exhibit one universal centralizer identity failing in some OML. This proves $\mathcal V_c\ne\OML$, but the implications for the original moving-polynomial criterion must still be justified.
\end{enumerate}
Finite tests of any of these constructions can be useful as checks of closure, but success on a finite list of term distinctions proves no universal separation. Similarly, failure of a proposed mechanism on a single lattice disproves that mechanism, not the existence of a different extension. Recent internal attack reports repeatedly encountered a modular cancellation assumption when trying to derive Hilbert identities by pushing mixed lattice terms through projections. Those reports are not treated as a published separation theorem; the structural reason can be seen from the noncommuting two-axis configuration itself. To advance the general problem one needs an independent construction method or a new universal invariant that is not merely the missing modular law.

\subsection{Restrictions on a moving polynomial from products}
Here an elementary product argument describes why a successful witness for Theorem~\ref{t:moving} cannot be expected to be a two-valued or chain-valued switch. Suppose $t(\bar a;x)$ is a term with $t^L(\bar a;b)=u\ne v=t^L(\bar a;c)$ in an OML $L$. For any infinite cardinal $\kappa$ and index set $I=\kappa\times\{0,1\}$, take the product $L^I$ and diagonal parameters $\Delta\bar a$. For each subset $S\subseteq\kappa$ use as moving input the tuple taking value $b$ at exactly one coordinate of each pair $\{(\xi,0),(\xi,1)\}$, with the choice specified by $S$, and $c$ at the other coordinate. The output has $u$ at the selected coordinate and $v$ at the other. Distinct $S,T$ give incomparable outputs: a differing pair presents both $u$ versus $v$ and $v$ versus $u$, at least one of which violates each of the two candidate product inequalities. This yields an antichain of cardinality $2^\kappa$. Thus a nonconstant term cannot have uniformly finite, chain-valued or bounded-width images in all models with arbitrary parameters. This argument does not use compatibility. It applies a fortiori to any putative nonconstant universally compatible term.

If the output is forced to be central in every OML, there is an additional direct obstruction. For a nonconstant witness, use $L^2$ and diagonal parameters with moving input $(b,c)$; its output $(u,v)$ is neither zero nor one if $u\ne v$. In the horizontal sum $L^2\boxplus MO_2$, retain that evaluation. The proper nonzero output is not compatible with any proper element of the other summand. Therefore it is not central in this OML. A central-valued moving term must be constant in every OML, in the sense of the identity $t(\bar a;x)=t(\bar a;y)$. This argument requires no classification of possible center algebras.

For universally compatible $t$, the outputs in the product are still pairwise compatible by identity preservation. Any large antichain they form belongs to a Boolean block, whose structure must permit that width. The correct target is an unbounded Boolean image, rather than a universally finite set of distinguished parameter terms. This supplies a methodological restriction, not a proof of nonexistence of all moving terms. Indeed the product operation preserves arbitrary pairwise compatibility, and an infinite Boolean algebra readily has large antichains. A successful obstruction must exclude that Boolean phenomenon itself rather than merely show that a particular finite-value template is impossible. Conversely a construction must prove the compatibility equation in every OML, not simply show that the outputs lie in a common context in one infinite special model.

\section{States and state-space invariants}\label{s:states}
\subsection{States, strong and weak embeddings}
A state $s$ on an OMP is normalized and additive on orthogonal joins. Vector states separate distinct projections and determine the order in a Hilbert lattice. A strong OML embedding preserves the full bounded lattice signature; an OMP embedding in the convention of \cite{HW} is injective and preserves orthocomplements and finite orthogonal joins. It need not preserve nonorthogonal meets or joins even if its source is a lattice. An order-reflecting OMP embedding is a further condition. A universal representation of an orthogonality hypergraph by projections summing to the identity on each edge need not be injective. These distinctions explain why state obstructions, undecidability of quantum satisfiability, and failure of strong representations cannot be transferred without further lemmas. Fritz \cite{Fritz} uses Slofstra's group-theoretic quantum-solution theorem to establish undecidability for a quasi-equational Hilbert-lattice problem. That theorem should not be read as decidability or undecidability of pure equations, or automatically as a classification of finite OMP embeddings. Harding--Wang \cite[Thm.~5.12]{HW} describe a finite OMP which cannot be embedded even into an arbitrary OML. Thus the weak embedding question is nontrivial already before the target is specialized to Hilbert space.

An important positive completion criterion, due to Guz, concerns a pure-state space $S$ of an OMP. Assume (i) for each nonzero event $x$ some $s\in S$ satisfies $s(x)=1$; (ii) whenever $x\nleq y$, some $s$ has $s(x)=1$ and $s(y)\ne1$; and (iii) for each $s\in S$ there is an event $x$ for which $s(x)=1$ and $s'(x)\ne1$ for all other pure states $s'$. Then the OMP is atomistic and its MacNeille completion is an OML \cite[Thm.~3.15]{HW}. In particular, the third condition is substantially stronger than point or order separation alone, and should not be silently omitted. This provides a genuinely positive structural regime in which an OMP completion is known to exist. 

The finite-height incidence approach also has a long history, including Greechie's examples of non-Hilbert-embeddable structures and his work on distributivity under compatibility \cite{GreechieStates,GreechieDist}. In a finite OML, atomic decompositions and Boolean blocks encode possible orthogonal sums, but their particular incarnation as subspaces must satisfy mixed lattice operations in addition to the block equations. For a finite OML, states form a finite-dimensional polytope: one variable per element, normalized at the top, with orthogonal-additivity constraints and nonnegativity. The state polytope of a finite centralizer $\Cent_L(B)$ and the image of the ambient state polytope under restriction need not agree. The centralizer decomposes into relative intervals; normalized local states with weights given by $s(b_i)$ describe its states. Conversely, extendibility requires solving all constraints from noncompatible elements. This suggests a structural question beyond the elementary elimination algorithm.
\begin{question}[State extension and separation]
Describe, for specified finite OMLs and Boolean interfaces, the facets of the polytope of extendible states, their dependence on the block incidence structure, and the conditions ensuring that the extending states distinguish every pair of points (or, separately, determine the order). For a quotient by a congruence, characterize the corresponding separation polytope among those states constant on congruence classes.
\end{question}
The projected-polytope description is elementary, not a facet classification. A meaningful structural result should bound or expose independent extension constraints as interfaces grow. Likewise, point separation is weaker than order determination, and neither by itself supplies a Hilbert lattice embedding.
\subsection{State-space invariants: independence and finite certificates}
The state space $\mathcal S(L)$ is a closed convex subset of $[0,1]^L$ in the product topology, since every orthogonal-additivity condition is a closed affine constraint in finitely many coordinates. It is compact by the product compactness theorem. On a finite atomistic OML states can be represented by one nonnegative real variable for each atom, subject to the sum of the variables over each maximal orthogonal atom decomposition of the unit being one. If two distinct atomic decompositions of a given element are used, their sums agree because each can be completed by the same decomposition of its orthocomplement; this observation verifies that the block equations determine a well-defined state. Thus feasibility of the state constraints, as well as existential pairwise order separation, is an elementary finite linear-programming question.

This is not a representation theorem. Historically, Greechie's stateless orthomodular lattices demonstrate that state existence itself imposes nontrivial conditions. A compact convex state space can be modeled by an OML independently of the shape of its center or its automorphism group. The following result concerns arbitrary OMLs, not merely geometrical ones.
\begin{theorem}[Harding--Navara 2000]
For any nontrivial OML $J$, nontrivial Boolean algebra $B$, and group $G$, there is an OML $L$ containing $J$ as a bounded subalgebra and satisfying $Z(L)\cong B$ and $\operatorname{Aut}(L)\cong G$. If $J$ admits at least one state, and $S$ is a compact convex subset of a locally convex Hausdorff vector space, one can moreover prescribe $\mathcal S(L)$ up to affine homeomorphism to be $S$.
\end{theorem}
The precise statements are \cite[Thms.~6.1--6.2]{HNembed}. The main construction first produces irreducible lattices with controlled symmetries, uses rigid summands to attach fibers indexed by the Stone space of the desired Boolean center, and imposes locally defined sections to realize it. A particularly instructive step in the state-space part of the proof is the use of a stateless component. Suppose $L_2$ has no states and $L_1$ has at least one. Then every state on $L_1\times L_2$ must have weight zero on $(0,1)$, since a positive weight would normalize its restriction to a state on $L_2$. Thus states on the product are in affine bijection with states on $L_1$. Meanwhile the center of the product is the product of the centers, and extra structure can be used to prevent automorphisms from interchanging factors. This mechanism explains the independence result; a center-counting invariant or the full automorphism group cannot alone classify the general state-space problem.

For finite OMLs, the corresponding geometric criterion can be made exact for individual states. An order-determining family of states satisfies
\[
 x\nleq y\quad\Longrightarrow\quad \exists s\in\mathcal S(L):s(x)>s(y).
\]
A strongly order-determining family has a different, stronger condition: a state exists with $s(x)=1$ but $s(y)<1$ for every pair $x\nleq y$. On a Hilbert lattice, take a unit vector in $x$ not in $y$; its vector state verifies precisely this property. A finite OML strongly embedded into a Hilbert lattice therefore has a strongly order-determining state family by restriction. Merely requiring distinct elements to have different state values somewhere is weaker; it does not imply the directed inequality. For finite sources, testing either condition reduces to finitely many constrained linear optimization problems. A rational certificate for feasibility or infeasibility of these linear programs does not prove or disprove Hilbert embeddability in the cases where the tests pass.

One can establish a hierarchy of equational consequences of such state assumptions. In a lattice with strongly order-determining states, let $x\to y=x'\vee(x\wedge y)$ be the Sasaki implication. If $s(x\to y)=1$, orthogonal additivity gives $s(x\wedge y)=s(x)$, hence $s(x)\le s(y)$. For $n\ge3$ put
\[
 G_n=\bigwedge_{i=1}^n(x_i\to x_{i+1}),\qquad
 G_n^{\rm rev}=\bigwedge_{i=1}^n(x_{i+1}\to x_i),
 \quad x_{n+1}=x_1.
\]
Whenever $s(G_n)=1$, monotonicity implies $s(x_i\to x_{i+1})=1$ for each $i$. Cyclic comparison forces all $s(x_i)$ to coincide, yielding $s(x_{i+1}\to x_i)=1$ by orthogonal additivity. One must not conclude $s(G_n^{\rm rev})=1$ from arbitrary state-one assertions on its factors, since finite meets need not be additive for noncommuting elements. Instead, for each factor strong order determination gives $G_n\le x_{i+1}\to x_i$, whence $G_n\le G_n^{\rm rev}$; reversal gives equality. This derives the Godowski cycle identities from the stated state condition. It exhibits a useful proof method that does not require modularity or a Hilbert coordinate system.

Megill and Pavi\v{c}i\'c \cite{MP} extend the program of testing equations: generalized orthoarguesian identities arise from geometry, Godowski and Mayet--Godowski equations from state constraints, and Mayet's vector-state equations involve different assumptions. Their 2010 work provides algorithms for generating Mayet--Godowski equations and gives examples separating the two associated equational classes. These are results about the corresponding equation families, not a complete equational axiomatization of Hilbert lattices. Failure of any Hilbert-valid identity gives a rigorous NO certificate for strong Hilbert embeddability; success against finitely many identities is no YES certificate. The distinction motivates combining exact finite countermodels with positive representation methods, rather than treating a longer test list as an increasingly complete classification without proof.

\subsection{Realization of state spaces and independence of algebraic invariants}
The presence of a state is much weaker than a usable representation of all lattice operations. To appreciate this difference, one may begin with finite incidence structures rather than operator models. Navara \cite[Proposition~2.1, Theorem~2.4]{Navara87} constructs finite Greechie orthomodular posets with many distant copies of vertices having identical state values. His initial example has eighteen atoms partitioned into three state-equivalence classes, on which a state is determined by three nonnegative numbers summing to one. Connecting copies of this structure increases the distance between prescribed vertices without changing the state constraints. Replacing three-element edges in a suitable general hypergraph by such gadgets permits state-isomorphic realizations in an OMP. But an arbitrary hypergraph cannot be so realized: three binary edges forming a triangle force all three values to $1/2$, whereas an orthomodular poset whose every block has two atoms has its complementary pairs independent and therefore more than one state. This negative example prevents an unrestricted transfer from linear constraints to finite OMPs.

The method was developed further in \cite[Proposition~2.8 and Theorem~3.1]{Navara92}: every compact convex subset of a locally convex Hausdorff vector space is affinely homeomorphic to the state space of a chain-finite OML. The proof realizes positive real scaling by countably many rational approximants and encodes a linear inequality with a slack variable in a hypergraph; applying this construction to a separating collection of finite-coordinate inequalities realizes the desired compact convex set. This realization concerns the convex body, not the algebraic operations of the model. The contrast with unital state spaces is sharp: his Proposition~4.2 shows that an affine two-dimensional state space of a unital OML is a triangle or a parallelogram and that both shapes occur. Indeed the face associated to an element $a$ is $\{s:s(a)=1\}$. Unitality reflects order on every compatible subset through these faces; a Boolean block of three atoms then provides the vertices of a triangle, while the absence of such a block leaves horizontal sums of two-atom Boolean blocks with cubical state spaces. In dimension two only two factors are possible.

Mayet, Navara and Rogalewicz \cite[Theorems~3.1, 6.1--6.3]{MayetRich} give stronger constructive control. A regulator is an OML with designated input and output atoms whose state values obey an equality of entry sums. Its defining extension conditions are chosen so that admissible binary input values can be lifted to binary states. Theorem~3.1 extends this lifting by reducing nonintegral values to extreme ones; the general regulators permit entries to have prescribed integer multiplicities. For a regulator of type $(n;p_1,\ldots,p_k;q_1,\ldots,q_l)$ the state sums satisfy
\[
 \sum_i p_i s(x_i)=\sum_j q_j s(y_j),\qquad
 \sum_i p_i=\sum_j q_j=n.
\]
The generalized regulator has the richness property (each nonorthogonal ordered pair admits a state with first value one and second value positive) exactly if $k,l\ge2$. It admits a state with both values one for every nonorthogonal pair exactly if $n\ge\max p_i+\max q_j$. Necessity of the latter follows by selecting a largest input entry of value one and forcing a largest output entry to zero: the other output entries cannot provide the required total if this inequality fails. Sufficiency uses the putative extension theorem with remaining output entries assigned a common value $p_i/(n-q_j)$. The binary-state condition is different: it requires suitable subsets of entries with equal integer weighted sums. These constructions show concretely why numerical feasibility, two-valued feasibility, and order-determination must not be identified.

There is also a genuine universal-algebraic distinction. For closed nonempty $C,D\subseteq[0,1]$, define $\mathcal L^C_D$ to consist of OMLs in which every noncompatible pair $a,b$ admits a state with values in $C,D$, respectively. Mayet and Pt\'ak \cite[Theorems~2.1, 2.3]{MayetPtak} prove that this is a quasivariety, and in the particular case $C=\{1\}$ it is a variety. To prove ultraproduct closure choose the witnessing states coordinatewise and take their ultrafilter limit; additivity is preserved and the target value sets are closed. In the special quotient argument for $C=\{1\}$, compactness of the state space and finite intersections of closed sets force a state to take value one on the entire preimage filter, which then descends to the quotient. Dropping closedness makes the ultralimit argument invalid, and the general quasivariety conclusion does not establish quotient closure.

These examples connect to the independence of invariants. Navara, Pt\'ak and Rogalewicz \cite[Theorem~2.3]{NavaraEnlarge} show that any nonstateless OML embeds lattice-theoretically into another OML with arbitrarily prescribed Boolean center and a prescribed nonempty compact convex state space. The extension first forces a selected state using rigid gadgets attached along suitable intervals. A Stone representation of the desired center then permits an algebra of locally constant functions, with stateless fibers outside a distinguished point so that every state depends on that point alone. The result is especially useful in separating the behavior of abstract OMLs from projection lattices of operator algebras.

Similarly, Navara and Tkadlec \cite[Theorem~3.3]{NavaraAuto} prove that every concrete quantum logic has a strong enlargement (one reflecting compatibility) with arbitrary prescribed Boolean center and automorphism group. In their construction distinguishable rigid fibers over the center's Stone space prevent unwanted permutations, while a distinguished fiber carries the desired automorphism group. Their Remark~3.4 states the lattice version with the additional hypothesis that the prescribed Boolean center has an atom; the unrestricted statement is about OMPs. On the other hand, Pt\'ak and Wright \cite[Theorems~2.2--2.4]{PtakWright} show that every quantum logic is a strong homomorphic image of a concrete one, and a very strong homomorphism (all finite lifts of a compatible family are compatible) from a concrete source forces concreteness of the target. Their construction uses a horizontal sum of maximal Boolean contexts and a Boolean center product. A homomorphic image of a concrete OMP is not, just on these grounds, a bounded lattice subalgebra of a Boolean algebra or a Hilbert lattice.

\begin{question}[Effective state-rich classification]
For a fixed finite incidence type or equational subclass of OMLs, characterize by a finite or effective set of tests the attainable state-richness conditions, and determine how such conditions interact with strong embeddings, quotients, and realizability by projection lattices.
\end{question}
The finite linear feasibility test is effective for a given finite operation table, and the cited regulator theorems give explicit witnesses for several state conditions. Attaining a state space is much less restrictive than realizing lattice meets or joining projections; a classification should state precisely which property is preserved. In particular a proof based only on the convex state body cannot classify arbitrary OMLs up to algebraic isomorphism, as the enlargement theorem makes explicit.

\section{Representations, incidence, and embedding}\label{s:representations}
\subsection{Incidence diagrams and exhaustive finite computation}

\begin{figure}[htbp]\centering
\setlength{\unitlength}{1mm}
\begin{picture}(100,34)
\put(9,8){\line(1,0){41}}\put(50,8){\line(2,1){41}}
\put(9,8){\circle*{2.2}}\put(29.5,8){\circle*{2.2}}\put(50,8){\circle*{2.2}}\put(70.5,18.25){\circle*{2.2}}\put(91,28.5){\circle*{2.2}}
\put(7,12){$b$}\put(27,12){$c$}\put(48,12){$a$}\put(68,22){$d$}\put(89,32){$e$}
\put(10,1){\makebox(80,4){two Boolean blocks sharing atom $a$}}
\end{picture}
\caption{A Greechie incidence example: the two segments from $b$ through $c$ to $a$ and from $a$ through $d$ to $e$ represent the blocks $\{a,b,c\}$ and $\{a,d,e\}$. The dots signify atoms, not Hasse edges. An orthogonal triple summing to $1$ gives an eight-element Boolean block; the shared event has the same complement in both blocks. The resulting tree-like pasting has no four-loop and lies in the finite Greechie lattice region.}
\label{fig:greechie}
\end{figure}

Greechie diagrams describe atomic orthogonal decompositions. In the common graphical regime where every block has three atoms and distinct blocks intersect in at most one atom, the absence of short cycles guarantees that the pasted structure is an OML. For the precise finite-hypergraph criterion with block size at least three, pairwise overlaps at most one, and no loops of length three or four, see the loop lemma cited in \cite[Sec.~3]{HNembed}. The atoms are vertices of the diagram and its blocks are maximal orthogonal decompositions of the unit. Conversely not every finite OML belongs to this restricted diagram class; large overlaps, block size two, and more general diagram representations require separate treatment. A finite list of diagrams satisfying the loop criterion is not a list of all finite OMLs of a given cardinality.

McKay, Megill and Pavi\v{c}i\'c \cite{MMP} developed isomorph-free exhaustive generation for such diagrams, accompanied by automated evaluation of OML identities. This is an important method for finding counterexamples rather than a decision procedure for unbounded finite validity. A computation must in particular specify whether bound means number of atoms, blocks, lattice elements or height. For a fixed finite carrier, all operation tables can also be enumerated and checked directly: reflexivity and transitivity of the derived order, all lattice equations, complement axioms, and orthomodularity can be checked exhaustively. The algebra is represented by its operation tables, not merely an unoriented incidence structure. After this validation, each $n$-variable identity needs at most $|L|^n$ evaluations. Canonical labelling removes isomorphism duplicates and can substantially reduce the search but cannot logically replace the finite carrier bound.

For illustration, suppose there are two distinct partitions of all atoms into maximal orthogonal triples or blocks, one with $m$ blocks and the other with $n$ blocks, $m\ne n$. In each partition the sum of atom weights is its number of blocks. Hence $m=n$ is necessary for a state, contradicting the presumed difference. Harding--Navara's web example \cite[Sec.~3]{HNembed} uses counts 12 and 13 to give a stateless lattice. This is an exact finite certificate, not an estimated statistical property. The contrast with all blocks of cardinality three is instructive: assigning $1/3$ to every atom in a lattice whose every maximal orthogonal atom family has exactly three members always yields a state, so state nonexistence cannot detect failure of representation in that entire uniform class. Other obstructions, such as strong state separation, orthoarguesian conditions or independent noncommutative relations, are needed there.

\begin{question}[Certificates on uniform finite-height classes]
For finite atomistic OMLs whose maximal orthogonal atom families have fixed size $k$, characterize strong Hilbert embeddability by an effective family of exact certificates, or give a reduction proving such a classification cannot be effective. In the cases of already claimed undecidability at a specified height, identify instead structural subclasses with provable decidability and nontrivial positive representations.
\end{question}
The uniform-state observation provides a concrete ceiling for any approach using only existence of a state. Computations that add a bound on atoms or blocks can resolve a finite catalogue, not the unbounded height-three problem. Any proposed undecidability theorem must retain the maximal-orthogonal-set size and height hypotheses; adding large blocks or nonuniform atomic decompositions to encode a reduction changes the class. This question relates directly to the recent Problem~7 manuscript's height-four claim and Sun's different height-three claim, but both require independent source audit before they can be used to delimit a proven classification.

\subsection{Strong Hilbert embedding versus weak realization}
There is a particularly revealing positive example in Harding--Wang \cite[Prop.~5.2, Rem.~5.3]{HW}. For $k\ge3$, the horizontal sum $B_{2^k}\boxplus B_4$ cannot embed strongly into any finite-dimensional Hilbert lattice since it is nonmodular, yet it has a strong embedding into the complex $L^2(\mathbb R)$ subspace lattice. Let $A_1,\ldots,A_k$ be the mutually orthogonal support subspaces for a measurable partition of the line into sets each of positive measure, and let $D$ and $D'$ be the frequency-support subspaces for the positive and negative half-lines. The Boolean algebra generated by the $A_i$ consists of the support subspaces for unions of partition pieces. Any proper union omits a set of positive measure. A function in $D$ whose time-domain support avoids such a set must be zero, by analytic boundary uniqueness for the corresponding Hardy functions, as used in the cited article. The same holds for $D'$ by reflection. Thus every proper nonzero member of the support Boolean algebra has trivial intersection with both frequency halves, and its joins with them are all of the full space by duality. This realizes the horizontal sum in precisely the strong signature, including nonorthogonal meets and joins. The proof uses an infinite-dimensional analytic fact not present in finite linear algebra.

The weak embedding of the same algebra is elementary even in finite dimension. In a horizontal sum of finitely many Boolean blocks one can choose arbitrary Boolean atom assignments separately in each block to obtain two-valued states. These states separate elements of different blocks as well as distinct elements within a block: choose one of the elements to be true and the other false when both are proper and lie in distinct blocks. The map into the power set of the finite set of all such states sends each element to the states selecting it and preserves orthocomplementation and orthogonal joins. Hence it is a weak embedding into a finite Boolean algebra, which can be represented by diagonal coordinate projections on a finite-dimensional Hilbert space. Its cross-summand nonorthogonal meets need not be preserved. This example supplies a precise positive/negative contrast among finite-dimensional strong embedding, infinite-dimensional strong embedding, and weak embedding. A theorem proved for one regime should not be stated for the others without an additional argument.

In the general finite hypergraph problem, a representation by projections $P_v$ satisfies $\sum_{v\in E} P_v=I$ for every edge. Positivity implies pairwise orthogonality inside an edge: for $P_w$ multiply the sum on both sides and subtract $P_w$ to obtain $\sum_{v\ne w}P_wP_vP_w=0$; each term is positive, hence $P_vP_w=0$. The projection assignment can nevertheless identify distinct vertices, including assigning zero to several vertices. For a finite OMP an injective weak embedding is a stronger condition than merely having such a representation. If a particular encoding uses all elements as vertices and all orthogonal unit decompositions as edges, complement and orthogonal sum relations follow from edge normalization, but injectivity still requires all pairwise inequations. An encoding using only atoms that admits nonunique decompositions must in addition verify that the joined projections are independent of the chosen atom sets.

In Fritz's reduction \cite{Fritz}, a binary observable with eigenvalues $\pm1$ is written $2P-I$ for a projection $P$. Commuting symmetries share a spectral decomposition, so a product equation with prescribed sign is encoded by allowed joint outcomes and their orthogonality relations. Using the undecidable quantum-solution problem for binary linear systems, the reduction constructs hypergraphs whose projection representations encode these solutions (Lemma~10 and Theorem~14 in the cited work). The implication to a quasiidentity is clear: the orthogonality and edge equations of the hypergraph, with conclusion $0=1$, are true for every assignment in a nonzero Hilbert space exactly when no representation exists. This is a result about a uniform word problem, not the unrestricted pure word problem. It is also not automatically a reduction to finite OMP embeddings, because the encoding may fail to produce an OMP and it does not by itself force injectivity.

\begin{question}[Faithful hypergraph realization]
Determine conditions on finite OMP incidence diagrams under which a projection representation admits a faithful, injective replacement, and identify explicit families where representations exist but no faithful representation exists. Determine whether a complexity reduction can stay inside the specified incidence class and preserve injectivity in both directions.
\end{question}
The positive strategy is to separate every distinct pair in some representation and take the finite direct sum of all these representations. This works in the weak signature because direct sum preserves the finite orthogonal sums and complements; the resulting mapping is injective by its pairwise separating components. Therefore the exact missing property is not the existence of a model but pairwise separability in the entire representation class. The same argument for strong representations requires every summand to preserve all lattice operations. A negative strategy can instead identify a pair forced equal in every representation and prove that this forced identity is a genuine consequence of the diagram. This proof need not enumerate all Hilbert dimensions; it may use a dimension-independent algebraic or operator obstruction.

\subsection{Embedding an OMP into an OML and decomposition posets}
Harding--Wang's Problem~9 asks for an ambient OML rather than a Hilbert lattice. It is a strictly different target class even though some obstructions coincide. Their Theorem~5.12 gives a finite OMP whose diagram admits no injective OML embedding. The proof uses extended Foulis--Holland distributivity on selected triples of commuting elements to force a specific nonzero event below two orthogonal events, hence to zero. The contradiction is neither a lack of states nor a dimension count. It demonstrates why the extension of partially defined sums to an orthomodular lattice is not an automatic completion of a poset.

A related OMP arises from product decompositions of sets. For a set $X$ a factor pair $(\alpha,\beta)$ consists of equivalence relations with $\alpha\cap\beta=\Delta_X$ and $\alpha\circ\beta=X^2$. Then $x\mapsto([x]_\alpha,[x]_\beta)$ is a bijection onto $(X/\alpha)\times(X/\beta)$: injectivity is the intersection condition and surjectivity is the relational-product condition. Swapping the relations defines the orthocomplement of the corresponding decomposition. The order requires inclusion in opposite directions and permutability of the relevant relations (Harding--Wang Theorem~5.14). Theorem~5.15 transfers the nonembedding example of Theorem~5.12 to the target of factor pairs via an analogous restricted distributivity law on permuting equivalence relations. Thus the obstruction is not specific to subspaces but reflects a common local algebraic principle.

\begin{question}[Decomposition representations]
For finite OMPs, characterize the existence of a faithful embedding into a factor-pair poset of a set, and compare the resulting class with those embeddable into OMLs. Determine whether any class of OMPs admitting one of the representations necessarily admits the other.
\end{question}
The known negative example is excluded from both targets; this is not proof that the two embedding classes coincide. A positive result must construct the required equivalence relations and verify complement, order, orthogonal sums and injectivity; a negative result must separate the targets with a model or prove impossibility. More generally, algebraic relations on equivalence pairs could serve as a testing ground for proposed abstract tensor-like extensions, provided one does not silently assume that the resulting factor-pair poset is itself a lattice. The embedding of such decomposition posets into OMLs is one of the explicit directions of the older survey, and it remains a natural comparison when assessing new constructions.

\subsection{The wider Harding--Wang programme}
For orientation, the original questions in \cite{HW} cover the following distinct mathematical domains. The completion and free-word assertions above are recent preprint results, not here independently certified journal theorems. Problem~4 includes free OL structure: if $b$ is a lattice complement (not necessarily the given orthocomplement) of $a$, must $a'\vee b$ and $a'\wedge b$ also be complements of $a$? This is distinct from the finite-subalgebra classification and the Boolean-cardinality question. Problem~5 asks decidability for pure MOL equations. Problem~6 concerns equations of closed Hilbert subspaces, where finite-dimensional theories, finite-factor theories and infinite-dimensional closed sums have different roles. Sun's recent preprint \cite[Thm.~1.1]{Sun} asserts equality and decidability of the pure theories of all infinite real and complex Hilbert spaces, including a syntax-tree complexity bound in $\exists\mathbb R\cap\mathrm{co}\exists\mathbb R$. Its simultaneous-realization argument is not independently certified in this survey. Even if validated, it is a result about unconditional identities, not rational witnesses or the stronger implication language used by Fritz. The remaining three questions ask for strong Hilbert representations of OMLs (Problem~7), Hilbert representations of OMPs (Problem~8), and OMP embeddings into OMLs (Problem~9). For finite strong embeddability, the earlier preprint \cite[Thm.~1.1]{Hstrong} asserts non-recursive enumerability of the positive full-table instances at height four, permitting either field and a fixed infinite-dimensional separable target, with a strictly positive state taking quarter-integer values. Its proof reduces the complement of the word problem of a fixed finitely presented solvable group by high-girth parity contexts and invokes F\o lner averaging and Baire category to obtain exact lattice operations. The later integrated preprint \cite[Thm.~6.1]{P7} asserts the stronger lightface $\Sigma^1_1$-completeness on finite simple nonmodular height-four OMLs all of whose maximal orthogonal sets of atoms have size four and which admit the state assigning $1/4$ to each atom; the stated result permits either field and any fixed infinite-dimensional target. Its reduction uses overlapping four-outcome measurements and operator transport with exact full-table recognition. These statements are checked against their distinct primary versions; independent verification of the complete reductions is not claimed. By contrast Sun \cite[Thms.~1.2--1.3]{SunEmbed} claims $\Pi^0_1$-completeness of the strong problem on a decidable class of finite simple nonmodular height-three OMLs, and $\Pi^0_1$-completeness for model existence and injective weak embeddings on another decidable class of height-three OMLs (with finite-dimensional weak embeddability $\Sigma^0_1$-complete). The general weak problem in unrestricted dimension is claimed $\Pi^0_1$-hard with a $\Sigma^0_2$ upper bound. In particular these results have different height and logical complexity restrictions; neither claimed proof has been independently reverified in this survey, and an arithmetical completeness theorem on a special class should not be described as the exact complexity on all finite inputs. Theorem~\ref{t:orbit} excludes arbitrary complete OML hosts for one OML in the strong signature; it does not dispose of every weaker OMP case. The strongly representable cases must in particular embed into a complete OML, but completeness alone is not a Hilbert characterization.

\begin{table}[htbp]\centering\small
\begin{tabular}{p{.05\linewidth}p{.27\linewidth}p{.33\linewidth}p{.22\linewidth}}
\toprule
HW & Question (paraphrased) & Main evidence & Remaining task\\\midrule
1 & Complete OML host & \cite{Hcomplete}: negative preprint claim; classical MacNeille failure insufficient & Independent audit; host classes\\
2 & Countable orthogonal joins in host & OML-side negative preprint claim & OMP-side separate\\
3 & Pure OML equations & Effective reduction via $F_\omega\hookrightarrow F_3$; \cite{Hword} undecidability claim & Finite ternary and height bounds\\
4 & Structure of free OLs/OMLs & Finite $F_2$, finite-support restriction; distinct external embedding and moving-term criteria & Original cardinality and classification; OL complements\\
5 & Pure MOL equations & $D_n$ and presented MOL results; recent unrestricted preprint claim & Audit geometric and arithmetic reductions\\
6 & Hilbert equations & Finite-dimensional/factor decisions; Fritz quasi-equations; Sun pure-equation claim & Infinite-dimensional pure theorem audit\\
7 & Strong Hilbert embedding & State/OA obstructions and restricted model families; new claims & General classification\\
8 & OMP into Hilbert & Hypergraph models and injectivity are different & Faithful partial representation criteria\\
9 & OMP into OML & Known finite nonembedding example, \cite[Thm.~5.12]{HW} & General criteria/decidability\\\bottomrule
\end{tabular}
\caption{Harding--Wang Problems 1--9: classical results, reported new claims, and remaining questions are distinguished. No author claim is reported as independently proved by this survey.}
\label{tab:hw}
\end{table}

\section{Additional structural, categorical and logical tools}
\label{s:tools}
\subsection{Amalgamation, irreducibility and epic subalgebras}
The original Boolean amalgamation theorem deserves a stronger formulation than the one stated in the 2021 survey. Bruns and Harding \cite[Thm.~5]{BH} prove that two OMLs with a common Boolean subalgebra admit a \emph{strong} amalgam in the OML variety: the embeddings into the target agree on the common Boolean part and have no additional intersection. The proof first extends the common Boolean part so that each element of each side admits extremal Boolean approximants, then constructs the appropriate finitely generated normal ideals of the partially pasted poset. The resulting finite-operation subortholattice is proved orthomodular, a separate and crucial step. It is not a simple assertion that every MacNeille completion of an amalgam is orthomodular. Their Theorem~4 shows a contrasting result: a non-Boolean variety generated by OMLs of uniformly bounded height fails Boolean amalgamation \emph{within that variety}. Therefore the use of the unrestricted ambient variety in the positive theorem is essential. Strong amalgamation does not require preservation of an infinite join, so this strengthening does not remove the above obstruction to iterated completion.

This phenomenon has a further structural counterpart. Harding \cite[Thm.~1]{Hsimple} proves that in every variety generated by OMLs of a uniformly bounded finite height, direct irreducibility and simplicity coincide, even for members of the variety whose own height is unbounded. The mechanism is a finite family of terms built using maximal admissible block matrices. One selects a lexicographically maximal size pattern of a matrix of blocks whose diagonals witness incompatibility. Bounded height controls row sizes and hence the whole pattern. Iteration of a term
\[
 P(z)=\bigvee_{i,j} ((z\vee a_{ij})\wedge(z\vee a_{ij}'))
\]
stabilizes after a uniform finite number of steps within each generating model, producing an element commuting with all marked entries. At the maximal admissible pattern the available commuting elements are only $0,1$. The paper turns this argument into appropriate equational terms usable in the generated variety; its proof uses additional matrix-normalization steps and should not be replaced by the iteration alone. This is a positive illustration of how uniformly bounded height can produce an algebraic control even when taking products and subalgebras would destroy the original height bound.

The related notion of an epic subalgebra means that any two homomorphisms from the ambient algebra agreeing on that subalgebra coincide, with their common codomain allowed in a specified variety. An inclusion can be epic without being surjective in a general algebraic category. Bruns--Harding \cite[Thm.~2, Cor.~1--2 and Thm.~3]{BHepi} reduce the nonexistence of proper epic subalgebras in bounded-height-generated varieties to the corresponding assertion on irreducible members, derive a finite effective test when the variety is generated by finitely many finite OMLs, and prove nonexistence of proper epic subalgebras in the varieties generated by height-at-most-three OMLs and by horizontal sums of Boolean blocks, respectively. The proof combines the admissible-matrix terms with a finite stratification and compactness of the Boolean center. In the height-three case, two distinct copies of an irreducible OML over a proper common subalgebra can be compared via their partial union structure; the small height restricts cross-order possibilities. This is useful for comparison with the amalgamation problem: separation of distinct morphisms is not the same issue as joining arbitrary two embeddings.

\begin{question}[Epimorphisms and effective dominance]
Determine whether every epimorphism in the variety of all OMLs is surjective. For subclasses with positive answers, characterize the precise mechanism that ensures separation of maps agreeing on a proper subalgebra, and determine whether the property is stable under passing to a larger or smaller subvariety.
\end{question}
This classical question is explicitly left open in \cite[Sec.~7]{BHepi}; its current status should be checked against later results before a claim of novelty. The bounded-height and horizontal-sum cases in the cited paper are positive examples, while the general proof obligation requires one pair of distinct maps separating any proper inclusion, or an explicit proper epic inclusion. A construction that only works for subdirectly irreducible algebras in a selected finite variety does not establish it for all OMLs.

\subsection{Positive completion regions, concrete OMLs and nonclassical geometry}
The MacNeille result of Bruns, Greechie, Harding and Roddy \cite{BGHR} is an important positive counterpoint: every OML in a variety generated by a single finite OML has its MacNeille completion in that variety. Their proof proceeds from Boolean powers of finite simple factors to subdirect powers and the general case, constructing polynomials which isolate selected components. It is stronger than merely producing an arbitrary complete host, since the original OML sits within its canonical cut completion. The 1990 theorem has the specific hypothesis of a single finite generator. Harding later proves the stronger result \cite[Thm.~3]{HmacII}: every variety generated by OMLs with a uniform finite bound on chain length is closed under MacNeille completion. The proof uses subdirectly irreducible factors, Pierce sheaves and the uniform finite chain bound; it does not extend to the variety generated by all finite OMLs, whose heights are unbounded. Harding \cite[Cor.~2.3]{Hmac} subsequently gives a counterexample within the variety generated by finite OMLs. His finite-chain representation of $K(L)$ also yields an explicit interval criterion for its MacNeille completion to be orthomodular (Proposition~2.1), and any bounded lattice $L$ has $K(L)$ embeddable into a complete OML (Corollary~2.1). These positive and negative results show that a completion classification by varieties is a genuine research problem rather than a restatement of the general nonembeddability theorem.

A concrete OML has a full set of two-valued states, enabling an order-reflecting set representation preserving orthocomplement and orthogonal joins. Godowski's observation, discussed in Harding \cite{Hconcrete}, is that the concrete OMLs form a variety. Every $K(L)$ is concrete; yet not every concrete OML belongs to the variety generated by all $K(L)$, as witnessed by a separating identity in \cite[Sec.~4]{Hconcrete}. Thus a construction preserving Boolean-chain data yields a proper part of the concrete-OML equational world. In Section~5 of the same paper a concrete OML is embedded in a concrete OML whose every element is a join of two or fewer atoms. This should be compared with the atomization stage of Harding's free scaffold: a useful extension can preserve extra structure in a restricted setting, but those restrictions must be explicitly transported when trying to prove a new universal theorem.

The recent Harding--Kornell article \cite[Thms.~4.4,4.9]{HKatomic} provides a geometric regime outside the finite-type constructions. The authors analyze complete OMLs whose complete subalgebras are atomic. They construct an infinite-height directly irreducible example with the covering property, using Keller's Hermitian space over a complete non-Archimedean valued field. For its orthogonal vectors a type in a value-group modulo doubles is available. A maximal orthogonal set in a closed subspace has a type set independent of the chosen orthogonal basis. On each Boolean block the type-set map is an injective complete homomorphism into a power set, proving the block is atomic. This is significant because infinite-height models with strong atomicity properties need not be classical Hilbert lattices, and hence local projection geometry cannot be identified with ordinary Hilbert space alone. It does not supply an abstract doubling theorem for arbitrary OMLs or a universal word-problem witness: the type invariant depends on the chosen Hermitian example.

\begin{question}[Closure under completions and model-theoretic transfer]
Classify subvarieties of OMLs that are closed under MacNeille completions or canonical completions, and determine the exact role of bound on finite generators versus finite height. Separately, study which geometric properties of completely hereditarily atomic OMLs permit faithful extensions or term separation beyond classical Hilbert models.
\end{question}
The finite-generated variety theorem above is a genuine base case; the 1991 counterexample shows that increasing to the variety generated by all finite OMLs already breaks it. Harding's canonical nonmodularity proof \cite{Hnoncanon} is particularly instructive: a direct system of subspace lattices with diagonal doubling embeddings preserves modularity in the directed union, but its canonical completion contains a pentagon, obtained using compactness and countable chains of subspaces. The doubling embeddings, although perfectly faithful for finite operations, cannot prevent the newly added completion values from violating modularity. This does not show that an arbitrary complete OML extension is impossible in that example, nor should failure of modularity be called failure of orthomodularity. It highlights why the choice of completion and morphism is mathematically consequential.

\subsection{Sasaki residuation and a dual semantics}
Sasaki projection is more than a convenient formula in a lattice proof. Chajda and L\"anger \cite[Thm.~6]{CLres} expand every OML to a left residuated bounded lattice groupoid by
\[
 x\odot y=(x\vee y')\wedge y,qquad
 y\to z=y'\vee(y\wedge z).
\]
This is exactly the adjunction above with reversed multiplication arguments:
$x\odot y\le z$ iff $x\le y\to z$. In addition, $(y\to z)\odot y=y\wedge z$ (divisibility), $y'=y\to0$, double negation and antitony hold. The resulting multiplication generally fails associativity or commutativity; one cannot substitute the theory of associative residuated lattices without further hypotheses. Their converse uses additional conditions in the residuated signature. The explicit term equivalence offers a route to translation of algebraic statements but is not a solution of them.

Fussner and St.~John \cite[Thm.~3.2, Cor.~4.12--4.13]{FSJ} study residuated ortholattices, which add a residual to the weaker ortholattice signature. They establish 1-regularity and algebraizability of the corresponding assertional logic. Their negative translation uses the residual-induced negation $x/0$ and its double iteration; the OML quotient-like structure is recovered on the stabilized part. The translation yields a conditional result: decidability of an equational theory of a suitable containing residuated variety implies decidability of OML. It did not assert that such a decidability theorem had been proved. In light of the more recent OML undecidability claim, this implication would instead become a potential obstruction to finding a decidable containing residuated variety. Carefully reading the direction of this implication prevents the common misunderstanding that a semantic embedding in a larger class transfers that class's hoped-for decidability without a theorem.

For finite-height orthomodular posets, Chajda--L\"anger \cite[Thm.~10]{CLomp} replace single-valued terms by operators formed from the minimal upper bounds $\operatorname{Min}U(x,y')$ and maximal lower bounds $\operatorname{Max}L(x,y)$. The product is obtained by meeting those upper bounds with $y$, and the implication by adjoining $x'$ to those lower bounds. The almost one-to-one reconstruction of the OMP from its residual structure recovers $x'$ as $x\to0$; the reverse direction requires the specified min/max identities and divisibility, contraposition and double negation. The finite-height assumption is operationally important for existence of extremal elements. These set-valued operators are not ordinary polynomial operations in an OML signature, so they cannot be inserted unchanged into a reduction of the free lattice word problem. The same authors \cite[Thms.~4.1--4.2]{CLdirectoid} treat generalized OMPs via assigned directoids, with majority terms and, under additional identities, Mal'tsev and congruence-regularity terms. The weaker generalized class and stronger algebraic variety differ; the resulting congruence properties should be attributed to the correct one.

Topological semantics offers a distinct representation. McDonald and Bimb\'o \cite[Thm.~4.5]{McD} establish a contravariant dual equivalence between OMLs and orthomodular spaces whose order, perpendicular relation, topology and distinguished subsets implement the algebraic operations. The lattice is recovered as clopen perpendicular-stable subsets, and morphisms are continuous weak p-morphisms; the representation and realization maps verify the natural equivalences. The soundness and completeness result of Theorem~5.8 for the quantum logic in the corresponding binary consequence language follows from this duality and the Lindenbaum algebra. This is a categorical classification of the entire representation theory, not a finite-state filtration or a decision procedure. A potential use for free extensions is to find a dual construction that preserves the relevant topological/order conditions while extending the old embedding. Such a construction is an additional theorem, not automatic from dual equivalence.

\subsection{Operative signatures and the limits of syntactic simplification}
Megill--Pavi\v{c}i\'c \cite[Secs.~2--4]{MPQA} give explicit translations between quantum connectives and standard lattice terms, with associativity and distributivity holding under specified compatibility hypotheses. The 96-element two-generator calculation cannot license associativity for arbitrary triples. Matou\v{s}ek--Pt\'ak \cite[Thms.~3.8,3.10--3.12]{MatPtakSym} obtain a different obstruction from symmetric-difference expansions (ODLs): embeddability of an OML into an ODL reduct implies separation by $\mathbb Z_2$-valued additive states, excluding Hilbert lattices of dimension at least four. Their real rank-three nonconvertibility example is not a claim of nonembeddability. Additive parity states are not Boolean-valued OML homomorphisms; odd block count with even incidence at each atom can obstruct their existence. Thus expansions by differences are genuinely constrained, not interchangeable with arbitrary Boolean rings.
The ninety-six-element two-generator algebra furnishes a particularly useful testing ground for proposed signatures. One must distinguish recovering a lattice by derived operations from regarding the newly introduced connectives as lattice operations themselves. Chajda \cite[Thms.~1--3]{ChajdaGroupoid} gives a term-equivalent presentation: put
\[
 x\circ y=(x\vee y)'\vee y.
\]
The five identities use $1=0\circ0$: $0\circ x=1$, $(x\circ y)\circ x=x$, $(x\circ y)\circ y=(y\circ x)\circ x$, the antitony identity
$(((x\circ y)\circ y)\circ z)\circ(x\circ z)=1$
and $(x\circ y)\circ y=(((x\circ y)\circ y)\circ0)\circ x$. The reverse construction orders elements by $x\circ y=1$ and recovers the join as $(x\circ y)\circ y$, complement as $x\circ0$, and meet by De Morgan duality. The first four equations give the order, least upper bounds and antitone involution; the last enforces orthocomplementation and the orthomodular law. Thus an effective translation preserves universal equations both ways. By contrast, the implication-based reducts studied by Megill and Pavi\v{c}i\'c \cite{MPimp} may merely have orthomodular principal filters in the absence of a global bottom element. Their earlier work \cite[Thm.~2.9,6.2]{MPded} shows that defining the order and the lattice operations by directly substituting quantum operations can fail a supremum axiom, while a specified one-operation algebra can nevertheless reconstruct the original lattice by a nontrivial term.

There is an equally informative negative result about equivalence terms. In $F_2\cong MO_2\times\mathbf2^4$, the six classical or quantum equivalence operations and their associated differences can be tested by finite closure calculation. Megill--Pavi\v{c}i\'c \cite[Thm.~2.3, Sec.~4]{MPequiv} show that complement is expressible from each such equivalence and zero, but lattice join is not recovered in the same signature. The point is not that there are no equational axiomatizations of any equivalence reduct; these reducts do not express the full OML signature in this manner. This is also an example of how a negative expressive-power theorem can be certified by a finite algebra, even though global word separation is not finite.

For generalized OMLs with relative difference, rather than a greatest element, Chajda, L\"anger and Maczy\'nski \cite[Thm.~3.1]{CLMring} set $x+y=(x\vee y)\ominus(x\wedge y)$ and $xy=x\wedge y$. The inverse expressions $x\vee y=(x+y)+xy$ and $a\ominus x=x+a$ (when $x\le a$) give a bijective presentation by Boolean pseudorings. Associativity of addition is equivalent to distributivity (Theorem~3.3). A related warning is Beran's observation \cite{BeranSol}, equivalent to a result of Marsden, that the derived-ideal sequence
\[
 I_{0}=L,\quad I_{j+1}=\operatorname{Id}\{(x\vee y)\wedge(x'\vee y)\wedge
       (x\vee y')\wedge(x'\vee y'):x,y\in I_j\}
\]
can terminate at $0$ after finitely many iterations only in a Boolean algebra. The proof descends through the derived ideals using uniqueness of complements on all their principal intervals. Therefore an analogy with the derived series of groups does not yield an independent solvable non-Boolean class.

The coupled right orthosemiring presentation \cite[Thms.~9--12]{CLsemi} uses the Sasaki product and its dual $x\cdot y=(x\vee y')\wedge y$, $x\odot y=(x\wedge y')\vee y$. The first preserves binary joins in its first argument by adjointness; duality gives the corresponding second structure. Their interaction and involution, rather than both distributive laws of an ordinary semiring, recover the OML. Chajda--Radeleczki \cite[Cor.~4, Sec.~5]{CRres} place these examples among involutive right-residuated lattice groupoids of Lukasie\-wicz type. An explicit orthomodularity identity must be imposed on that larger class. Consequently translations can make verification and proof search easier, but they preserve the difficult word problem when term equivalence holds; passing to a weaker reduct is not a resolution of that problem.

For posets without all binary joins, Chajda--L\"anger \cite[Thms.~9--10]{CLcond} use the partial operations $x\odot y=x\wedge y$ ($x'\le y$), $x\to y=x'\vee y$ ($y\le x$). Conditional adjointness, divisibility and an orthogonality condition recover the OMP. Hala\v{s}--Plojhar \cite[Thms.~2--3]{HPcong} examine principal-filter congruences in orthomodular implication algebras. Let $D_p$ be the proposed congruence kernel at $1$ intersected with $[p,1]$. The induced sectional congruences must agree on overlapping filters and satisfy an additional compatibility relation for changes of relative complement. They then recover a global relation by testing $x\vee y$ against $x$ and $y$ in the corresponding filters. This explains why independently assigning local congruences is not enough to construct a new algebra. A different totalization, by choosing bounds to make a $\lambda$-lattice, gives equational classes for skew orthomodular posets \cite[Thms.~3--10]{CKLposet}; these chosen operations need not be associative.

A useful complexity comparison is the ground-axiom orthologic of Guilloud and Kun\v{c}ak \cite[Thm.~3.8]{GKorthologic}: its finite-formula proof search with a fixed list of ground axioms admits a quadratic bound in the formula count (with a multiplicative axiom-list factor). The key is memoization of two-formula sequents with restricted cuts. Orthologic is weaker than the universal OML equational calculus. The orthomodular identity is universally instantiated, not a finite collection of ground assumptions, so there is no conflict with OML undecidability.

\subsection{Orthogonality spaces and categorical morphisms}
For a symmetric irreflexive relation $\perp$ on a set $X$, put $A^\perp=\{x:x\perp a\ (a\in A)\}$ and $\mathcal C(X)=\{A:A=A^{\perp\perp}\}$. This complete ortholattice need not be orthomodular. The Dacey condition, that maximal pairwise orthogonal subsets of every closed set generate that set by double perpendicular, is one way to impose orthomodularity. Lindenhovius--Vetterlein \cite[Thms.~3.5,3.13]{LVsasaki} use Sasaki maps onto closed subsets. Their characterization of irreducible point-closed Sasaki orthosets of rank at least four yields a generalized orthomodular Hermitian space, not necessarily over the classical Hilbert scalar fields. Paseka--Vetterlein \cite[Thm.~4.5]{PVlinear} characterize linear orthosets of rank at least four as lines of anisotropic Hermitian spaces. The finite-rank parallel by Emir--Paseka--Vetterlein \cite[Thms.~14--15]{EPVfinite} identifies prelinear orthosets with finite-height modular ortholattices and adds linearity for the irreducible case. Finite rank is not finite cardinality. Conversely, finite nonmodular height-three Greechie examples do not satisfy the modular representation hypotheses. Even changing the field to a finite field is nontrivial: Chajda--L\"anger \cite[Thms.~13--14]{CLfield} construct a non-Boolean OML as an ordered subposet of a finite-field subspace lattice when the field characteristic does not divide the dimension, through an orthogonal coordinate basis and a full-support vector. This need not be a sublattice with inherited joins; the ambient form can have isotropic vectors.

The categorical construction of OMPs over bounded posets clarifies a different aspect of freeness. Jen\v{c}a \cite[Thm.~4]{JencaEA} proves that effect algebras are algebras for the Kalmbach monad on bounded posets. An even chain $(x_1<\cdots<x_{2n})$ is evaluated by the orthogonal sum of the differences $x_{2i}\ominus x_{2i-1}$; the monad multiplication combines chains by symmetric difference. A later monadicity theorem \cite[Thm.~3.1]{JencaOMP} concerns the forgetful functor from OMPs to bounded posets with involution. It uses limits, a cardinality bound for generated OMPs and Beck's criterion, not a presentation of OMLs by bounded lattice homomorphisms. In the orthogonality space of intervals of a poset, Jen\v{c}a \cite[Thms.~4.10,4.12]{JencaInt} characterizes finite bounded lattices via the Dacey condition and identifies the closed-set lattice with the Kalmbach construction in that setting.

The dagger-kernel approach leads to another construction. Heunen--Jacobs \cite[Lemmas~3,6, Prop.~24]{HJdagger} show that kernel subobjects in a dagger kernel category form OMLs; complement is given by the kernel of the dagger of a kernel arrow. Jacobs \cite[Thm.~3.5]{Jacobs} equips the category of OMLs and antitone Galois connections with dagger kernels, and reconstructs Foulis semigroup structure on endomorphisms. The complete-OML category with orthogonality-adjointable linear maps of Botur--Paseka--Smolka \cite[Thm.~3.12, Lemma~4.1]{BPSdagger} has dagger kernel of $f:X\to Y$ the inclusion of $[0,f^*(1)']$ in $X$, $f^*$ the orthogonality adjoint, and zero-epimorphism criterion $f(1)=1$. This is not a criterion for being a surjective bounded OML homomorphism. Paseka--Vetterlein's closure functor \cite[Thms.~6.7,6.9,6.12]{PVcat} relates categories of orthosets with adjointable maps to complete lattice versions and yields an equivalence in a restricted atomistic setting with basic-element preservation.

Binder--Pt\'ak \cite[Thm.~3.3]{BPclopen} represent arbitrary OMLs as clopen lattices of compact Hausdorff \emph{closure} spaces. Central ultrafilters separate points, and the proof uses the finite-intersection property for compactness; joins are closures of unions and meets interiors of intersections. When one factor is central, both reduce to set operations. For a nonclassical OML the closure space need not be a topological space in the usual sense. Thus this representation and McDonald and Bimb\'o's modern topological duality do not identify OML with a Boolean field of sets. Compatibility of Boolean contexts can also be expressed by monotone inter-context translations in Brunet's representation systems \cite[Props.~12--16]{Brunet}; the lattice reconstruction requires specific least compatible majorants.

\section{Probability, local states, and measure extension}\label{s:probability}
Mayet--Godowski equations, studied algorithmically by Megill--Pavi\v{c}i\'c \cite[Secs.~III--IV]{MG2006}, give further equational necessary conditions from strong state families: linearly constrained block weights are used to discover identities whose violation can be checked in finite lattice diagrams. Witnesses separating this family from the Godowski family do not characterize Hilbert embeddability. The continuous-geometric result of Herrmann \cite[Thm.~2(4)--(5), Sec.~8]{HerrmannThird} gives a distinct positive case: the equation theory of each type II$_1$ factor's projection lattice agrees with the common finite-dimensional Hilbert equational theory, and the common theory of the class of finite Rickart $C^*$-algebra projection lattices is the same. This last statement concerns the class and does not give equality for every individual finite Rickart algebra. It is not a theorem about infinite-dimensional classical Hilbert lattices.
Rogalewicz \cite[Thm.~3]{Rogpaste} proves that the blocks of every OMP form a pasted family in Dichtl's sense. Given a common element $m$ of two blocks, the proof constructs the four-cycle demanded in the pasting condition by mixing the Boolean slices below $m$ and $m'$. Existence of such mixed blocks is proved in the original OMP, rather than assumed in an arbitrary proposed incidence structure. Habil \cite[Thms.~3.6,3.8]{Habilpaste} shows that two orthoalgebras can be pasted along corresponding sections $I\cup I'$ where $I$ is an order ideal and the isomorphism preserves the two parts. Their quotient disjoint union admits a well-defined partial sum because each orthogonal pair has representatives in a common summand. OMP factors yield an OMP, not necessarily an OML. Their example of two copies of $\mathcal P(\mathbb Z)$ pasted over the finite/cofinite section loses countable orthocompleteness: the infinitely many even singletons have incomparable even-set upper bounds on the two sides and no least upper bound. The result relates to the preceding completion problem but is not itself a counterexample to embedding each individual summand. For OMLs that are horizontal sums of Boolean algebras, Chajda--L\"anger \cite[Thm.~5, Prop.~9]{CLhorizontal} characterize the class by compatibility transitivity outside $0,1$ and the conditions $x\wedge y=0$, $x\vee y=1$ for incompatible pairs. The congruence theorem shows simplicity when at least two summands are nontrivial; the one-summand Boolean case is not simple in general. They prove that the variety generated by these sums is proper inside OML. A horizontal-sum construction is therefore useful for negative checks such as the central moving-term test above, but its unrestricted iteration is not sufficient evidence for term separation.

State existence, state separation, valuations and local additivity are different properties. Pulmannov\'a \cite[Thms.~12--13]{PulStates} shows that a full family of states on an ortholattice forces orthomodularity, and a full family of valuations forces Booleanity. The latter proof compares Sasaki projections of pairs via perspectivity, which valuations cannot distinguish. An OML with a unital family of $P$-states, whose null events can be added to an arbitrary join without changing its value, is Boolean. The implication uses the fact that zero sets of such states are $p$-ideals and separates nonorder using proper $p$-ideals. These conditions are much stronger than ordinary finite additivity; failure of the strong conditions is not equivalent to absence of any state.

A separate issue is whether probability measures extend. Rie\v{c}an \cite[Main Theorem]{Riecan} proves unique extension of a subadditive countably additive probability measure on an orthocomplemented sublattice of a $\sigma$-continuous OML to the $\sigma$-complete orthocomplemented sublattice it generates. Outer approximations and monotone continuity are crucial to the extension. Neither subadditivity nor $\sigma$-continuity follows merely from the OML laws. Accordingly the theorem applies to a given host under stronger hypotheses, and does not solve the complete-host problem or assert arbitrary state extension. Pt\'ak--Weber \cite[Thms.~2.6,2.7,2.11,2.13]{PWpartial} distinguish additivity relative to a specified Boolean subalgebra from additivity throughout the logic. They construct an OML with prescribed nontrivial center admitting no 2-center-additive state, using the bounded Boolean power of a stateless Greechie OML. Their finite 3-homogeneous logic example excludes a two-valued 1-$B$-state for a chosen three-atom block; it is an OMP construction. Conversely a finite Greechie lattice has a two-valued 2-$B$-state selecting any prescribed atom, where $B$ is a block. Their proof uses cycle exclusions so assignments on the blocks intersect consistently. Local state existence therefore cannot by itself force a global probability measure.

The complementary computational perspective appears in Pavi\v{c}i\'c \cite[Sec.~4, Fig.~2]{PavUnique}. Within a regular diagram census with equal numbers of atoms and blocks there are five 35--35 examples, four with exactly one state; the single 36--36 diagram and eight 38--38 diagrams have a unique state, while no 37--37 diagram occurs in that census. In the unique-state cases all atoms have value $1/3$. The procedure enumerates incidence graphs, enforces loop constraints, and tests the linear equations for state weights. These numbers do not classify all finite OMLs of a prescribed cardinality. They show why exact incidence assumptions and the rank of the block-state system must accompany any stated minimality. A future classification of representable OMLs must test actual injective lattice embeddings in addition to a state feasibility condition.

\subsection{Probability models: where the extra assumptions enter}
For a separable real or complex Hilbert space of dimension at least three, the theorem of Gleason \cite[Thm.~4.1]{Gleason1957} represents normalized countably additive lattice measures by $\mu(X)=\operatorname{tr}(TP_X)$, where $T$ is positive trace class and has trace one. The proof constructs a nonnegative frame function on rays, proves its quadratic-form representation on real three-dimensional subspaces, extends that form by polarization, and uses its basis sum to obtain trace class. Neither a state on an arbitrary OML nor a finitely additive state on an infinite Hilbert lattice automatically falls under this representation theorem. In particular an abstract state polytope encodes additive weights but generally not transition probabilities, tensors or instruments. An explicit operational model must specify those additional operations.
\section{Measurements, sequential operations, and contexts}\label{s:measurements}
\subsection{Small context posets and decompositions}
The directions reconstruction also leads to operator algebras and quantum logic. Harding--Lindenhovius \cite{HLgeo} characterize orthogeometries by points and lines corresponding to four- and eight-element Boolean contexts of an OMP; using a Dye-type theorem, they lift the construction to AW* algebras with normal Jordan homomorphisms outside type-I$_2$ summands. The result concerns Jordan multiplication, not an automatic recovery of the orientation of all associative products. Harding--Heunen \cite[Thms.~3.3,3.12,4.5]{HHtopos} show that in the von Neumann setting the reduction to Boolean contexts with at most eight elements retains the Kochen--Specker obstruction and, absent a type-I$_2$ summand, the correspondence between states and measures on the restricted spectral presheaf; automorphisms of the full and short context posets correspond. These results give a positive example of a small-context reduction. They do not assert that only finitely many such contexts exist, nor a finite-model property for arbitrary OMLs.

Harding and Pt\'ak \cite[Prop.~4]{HPset} study a weaker state-like representation of general OMPs, in which additivity is required when at least one summand is central and separately within a given Boolean subalgebra. Maximal central ideals characterize the two-valued such maps; extremal extension avoids complementary pairs and preserves the appropriate prime-ideal data. This differs from a genuine measure additive for every orthogonal sum. In the decomposition approach of Harding \cite[Thm.~3.5]{Hdecomp}, a relational factor pair is equipped with complement by exchange and its orthogonal join is
\[
 (\alpha,\alpha')\oplus(\beta,\beta')=(\alpha\circ\beta,\alpha'\cap\beta')
\]
under the prescribed orthogonality/permutability. It defines an OMP even over algebraic and topological structures unrelated to a Hilbert space. In a companion paper \cite[Thms.~3.4--3.5]{Hdecompstates}, the factor-pair poset of a set $X$ admits a state exactly when $X$ is finite with more than one element; in the finite case logarithms of factor cardinalities provide the state. The proof also exhibits a finite OMP embeddable into a countable set decomposition poset but none for finite $X$: the finite source is stateless, while every finite target has a state. This is an intrinsic finite/infinite distinction in an alternative representation theory, and offers a concrete analogue of the Hilbert dimensional obstruction discussed earlier.

Lehmann \cite[Thm.~7]{LehmannAnd} investigates sequential conjunction in a language based on Sasaki product and negation. His classes of valid implications for orthomodular, modular and selected Hilbert structures are distinct from the full lattice equation problem; in an infinite-dimensional Hilbert model raw images under projection can be nonclosed and so the chosen domain of subspaces matters. Megill--Pavi\v{c}i\'c \cite[Thms.~4.5,4.7]{MP2000} verify the 3- and 4-orthoarguesian comparison and its strictness by a finite OML witness, independently of general state existence. This makes clear that multiple kinds of obstruction to Hilbert representability are available, and that no one finite family of tested equations is certified to decide representability.

\subsection{Operational meaning and a two-dimensional control}
A projective measurement on a Hilbert space is a finite family of mutually orthogonal projections with sum $I$. Its nonzero outcome projections are the atoms of the generated Boolean context, and a state yields a normalized probability distribution on that context. For an abstract OML, a finite orthogonal decomposition of $1$ gives the same combinatorial data. It need not, however, supply any state, instrument or operational update law. In particular the lattice operation $\pi_P(X)$ in a Hilbert model is the closure of the range of the restriction of $P$ to $X$, not a probability or a quantum channel. For a density operator $\rho$ with $\operatorname{tr}(\rho P)>0$, the Hilbert projective update is instead $\rho\mapsto P\rho P/\operatorname{tr}(\rho P)$, using the operator product and a state. The latter expression is not defined by the bounded OML signature. A minimal counterexample to identifying measurement with lattice meet is obtained by taking two distinct nonorthogonal lines in a two-dimensional Hilbert space: their meet is zero, while the Sasaki projection of one onto the other is the second line. The overlap probability varies continuously with the angle and is not determined by the abstract six-element horizontal sum generated by the lines and their complements.

The appropriate question for an abstract event algebra is therefore which extra values and maps are needed to realize changes of state, while respecting contextual additivity. A realization by projections supplies much more than a set of commuting contexts. Extending the language by effects and defining positive operator-valued measurements adds even more structure: unlike projections, effects need not be idempotent, and even two summable effects need not commute. The Gleason-type result of Busch \cite{BuschEffects} makes the difference concrete: countable additivity on all effects of a complex Hilbert space determines a positive trace-class density operator, including in dimension two. This is stronger data than finite additivity on orthogonal lattice events. It is not an assertion that every abstract OML admits an effect-algebra embedding with these state-extension properties.
\section{Composition of quantum event structures}\label{s:composition}
\subsection{Why compatible factors are not a tensor theorem}
An algebraic coproduct is not the physical tensor of independent systems. Foulis--Pt\'ak \cite[Thm.~4.11]{FPtensor} give a constructive positive result with one Boolean factor: for Boolean $B$ and orthoalgebra $L$, take finite Boolean partitions of $1$ labelled by elements of $L$; identify two labellings when common refinement agrees. Orthogonality and partial addition are checked on common cells. Every class is the finite orthogonal sum of elementary labelled cells, and the universal bimorphism proves the construction is the OA tensor, also described by a bounded Boolean power. For finite Boolean $B$ with $n$ atoms and OML $L$, this reduces to $L^n$. It does not supply the external copy of $MO_2$ in an arbitrary OML that Problem~4 requires.

Ischi \cite[Thms.~1--3]{Ischi03} studies complete atomistic orthocomplemented lattices whose atoms are pairs of atoms of the two factors and which satisfy explicit conditions on the coordinate embeddings, fiber reflection and product symmetries. The join of two atoms differing in both coordinates is forced to contain only those two atoms; under the covering law the central-cover argument forces a classical factor. Orthomodularity produces an analogous obstruction through perpendicularity of the two atoms. In the more general $S$-product result of \cite[Thm.~6.4]{Ischi05}, coatomistic weakly connected factors with specified transitivity (and separate qubit cases) admitting an orthocomplemented product have the separated-product lattice. The proof identifies complements of coordinate coatom unions as atoms using factorization of automorphisms and disjointness of their images. The hypotheses exclude atoms entangled between coordinates; this theorem does not prohibit constructions with a larger atom space. This is why Hilbert doubling is not replaced by a product of point sets.

Categorical complementarity \cite[Thm.~16]{HeunenComp} provides a positive result about copyable kernels under specified dagger-monoidal assumptions: disjoint copyable kernels are orthogonal and, with complement closure, the corresponding contexts are Boolean. This is a structural characterization of a chosen classical context, not an existence proof for a non-Boolean commuting external factor.

\section{Quantum information applications and their algebraic prerequisites}\label{s:qi}
\subsection{Contextuality is a constraint on global assignments}
A finite collection of projective contexts yields a system of linear normalization equations for deterministic $0/1$ assignments. The eighteen-ray example of Cabello--Estebaranz--Garc\'ia-Alcaine \cite{Cabello18} illustrates the point in $\mathbb R^4$: nine bases each contain four of the rays, with every ray appearing twice. Summing the requirements that every basis have exactly one true event gives an even integer on the left and nine on the right. Thus there is no context-independent deterministic assignment, although the configuration is itself Hilbert-realized. A contextuality witness is not a proof of nonembeddability into a Hilbert lattice. Conversely the existence of a normalized additive state, not necessarily two-valued, is far weaker than a Hilbert realization. This distinguishes the two different uses of finite incidence graphs in Sections~\ref{s:states} and~\ref{s:representations}.

\subsection{Correlation feasibility and decision problems}
Projection families with finite orthogonal sums summing to the identity encode finite measurement models. Fritz's construction \cite{Fritz} via group-theoretic quantum solutions shows an undecidable feasibility question for particular hypergraph representations. It yields undecidability of a quasi-equational word problem, with fixed finite premises changed as part of the input. This is the direct connection between local event-algebra relations and quantum-information constraints. It is essential to keep the semantics of representations separate: finite-dimensional existence, existence in an arbitrary Hilbert space, injectivity, order reflection, and strong preservation of all lattice operations require different hypotheses.

A useful second comparison is the noncommutative graph of a quantum channel, a self-adjoint operator subspace containing the identity. For finite-dimensional quantum channels, Duan--Severini--Winter \cite[Thms.~8--9 and Cors.~10,13]{DSW2013} study a stabilized Lov\'asz quantity with a semidefinite-program characterization and multiplicative properties, giving bounds on entanglement-assisted zero-error communication. This structure contains linear operator sums, matrix ampliations, and a pairing from the trace: it is not an OML of events. To derive such a capacity from an abstract OML one would first have to control the passage from event relations to channel operator systems. A finite witness for an OML invalidity does not provide a quantum-channel capacity estimate. Consequently the appropriate open direction at the OML level is a precise representation-and-composition theorem recovering a specified operator-system invariant, or an explicit pair of event structures with the same OML data but different physical realizations. A general complexity-theoretic separation between quantum classes does not follow from the structural results surveyed here.

\subsection{The scope of applications}
The following comparison identifies the extra data needed for applications; these are not new algebraic equivalences:
\begin{center}\small
\begin{tabular}{p{.30\linewidth}p{.57\linewidth}}
\toprule
Task & Additional structure beyond an abstract OML\\\midrule
Deterministic contextuality & Chosen finite orthogonal contexts and a $0/1$ assignment criterion.\\
Statistical prediction & A state and a specified measurement.\\
Sequential probability & An update or instrument, not merely the Sasaki projection.\\
Independent systems & A physically appropriate composition, including nonproduct events.\\
Quantum channels/capacity & Operator-system, matrix-order and channel data; no intrinsic abstract OML definition asserted.\\
Quantum complexity & An encoding, computational model and resource measure; OML decision bounds alone do not classify quantum computation.\\\bottomrule
\end{tabular}
\end{center}
\section{Research directions and proof obligations}\label{s:programme}
\subsection{A research programme with falsifiable obligations}
The results above suggest research targets of different types. The following list separates the given Harding--Wang questions from proposed refinements; a historical question is not thereby asserted to be currently open.
\begin{enumerate}
\item \emph{Completion (Problems 1--2).} The orbit obstruction presented above excludes a complete host for a countable three-generator example, subject to the cited author's theorem. The next structural classification asks for embedding-host criteria on a specified OML subvariety, not a repetition of that obstruction. The uniform bounded-height result and the counterexamples within the variety generated by all finite OMLs show which boundary to investigate.
\item \emph{Free word problem (Problem 3).} The three-variable reduction for unrestricted OML validity is already supplied by Harding and, conditional on the sixty-variable undecidability proof, Corollary~11.3 of the recent preprint. The unresolved tasks identified here are the independent review of that proof and the finite-validity problems in the ternary fragment and at height three. An effective search limited to finite countermodels cannot separate every OML nonidentity if the cited finite-model separation failure holds. The distinction between sound system, finite presentation, and unconditional identity must be maintained.
\item \emph{Uncountable Booleans (Problem 4).} The $\Delta$-system criterion and centralizer separation formulation isolate a finite-parameter proof obligation, not a solution. A proposed intermediate negative-side route is a faithful extension for an equation-separating class, equivalently the free-algebra injection of Proposition~\ref{p:extension}. Both are sufficient for a negative answer to the original cardinality question by the rigidity implication in \cite[Thm.~9.1]{Hmoving}, but necessity is not established. The positive direction demands an actual universally commuting nonconstant moving term. Products exclude fixed finite-width and central-valued templates; the existing representation and composition results constrain but do not solve the extension obligation.
\item \emph{MOL decidability (Problem 5).} The specified $D_n$-variety and finitely presented results are established benchmarks. The recent unrestricted claim must be checked separately, in both directions of reduction and with its arithmetic dependency. In particular, a decision/complexity theorem on rational Hermitian geometries does not follow from the corresponding theorem for real finite-dimensional subspace lattices.
\item \emph{Infinite Hilbert lattice equations (Problem 6).} Finite-dimensional refutability admits real algebraic certificates, while infinitely dimensional closure and projection images are additional variables in the mathematical argument. A resolution must treat the original infinite-dimensional identity problem rather than replace closure by algebraic sum or permit arbitrary premises. The recent contradictory-looking decision and undecidability results in different signatures warrant independent cross-checking, not automatic conflation.
\item \emph{Strong Hilbert embedding and weaker OMP realization (Problems 7--8).} Precise classes, scalar fields and preservation/reflection conditions must accompany complexity claims. The cited height-three and height-four theorems are author claims in distinct preprints, not newly established theorems of this survey. For classification, state polytope feasibility and individual equational identities are tests with known failure modes, while a faithful realization requires simultaneous meet, join and complement preservation or the exact partial operations of the weaker problem.
\item \emph{OMP into OML (Problem 9).} Boolean block reconstruction and pairwise section gluing are constructive prerequisites; they produce an OMP, not a lattice host. The existence of a nonembeddable finite OMP is already known by \cite[Thm.~5.12]{HW}. The further task is a necessary-and-sufficient representation criterion, an algorithm for unrestricted finite inputs if one exists, or a theorem delimiting a new class. An embedding preserves the source operations required in the OMP signature; it need not preserve or reflect arbitrary nonorthogonal meets and joins. The finite/cofinite section example illustrates why countable completion cannot simply be appended.
\end{enumerate}
Additional classical targets include sharp bounds on finite block covers, the characterization of finite bounded subalgebras of free OMLs beyond the Boolean-character obstruction, surjectivity of epimorphisms in OML, and the identification of which closure-preserving constructions respect the intended morphisms. Each question has a clearly observable success criterion: a sharp extremal family and bound, a necessary-and-sufficient criterion with proof, a global epimorphism theorem or proper epic inclusion, and a faithful extension theorem or explicit obstruction, respectively. Counts of successful restricted constructions are not substitutes.

The seventeen preceding questions are not seventeen variants of the same conjecture. The following typed target register indicates admissible evidence for each. It is also an index to the chapter-level discussions. A new theorem must satisfy its row's stated success condition, not merely furnish another isolated example.
\begin{center}\small
\begin{tabular}{p{.05\linewidth}p{.30\linewidth}p{.55\linewidth}}
\toprule & Object and method & Target distinguishing known from open\\\midrule
1 & Varieties; simple generators & Classify an explicitly larger subvariety interval; horizontal-sum downsets already classified.\\
2 & Context reconstruction & Give effective consistency/reconstruction on a prescribed incidence class; complete contexts already reconstruct.\\
3 & Free completion & Construct faithful complete hosts for specified $F_\kappa$, or prove a free-source obstruction; quotient obstruction insufficient.\\
4 & Orbit obstruction geometry & Prove necessary/sufficient witness conditions on a selected class of projection orbits.\\
5 & Relative completion & Extend over a fixed Boolean interface while preserving source laws and required joins; Boolean amalgamation alone lacks completeness.\\
6 & $\Eq_3(\mathrm{OML}_{fin})$ & Total algorithm or reduction preserving three variables; finite refutation enumeration is only a semidecision.\\
7 & $T_{h,n}$ & Decide the selected unsettled pair $(h,n)$ without increasing either parameter.\\
8 & Finite free subalgebras & Characterization with both directions; Boolean character necessary, not known sufficient.\\
9 & Finite presentations with compatibility & Give uniform decidable/undecidable fragment depending on graph, with exact equational interpretation.\\
\bottomrule
\end{tabular}

\medskip
\begin{tabular}{p{.05\linewidth}p{.30\linewidth}p{.55\linewidth}}
\toprule & Object and method & Target distinguishing known from open\\\midrule
10 & External centralizers & Construct a separating family or prove a separating identity; the latter alone is not a moving term.\\
11 & State extension & Extend prescribed states with exact original values or give a witnessed failure on a specified class.\\
12 & State-rich finite OMLs & Characterize a feasible state class beyond linear feasibility of each input; nonrepresentation may persist.\\
13 & Uniform finite-height certificates & Obtain certified decision or hardness preserving height and block-state constraints; bounded census not enough.\\
14 & Faithful hypergraph realization & Show pairwise separation for given input class, or exhibit forced equalities preventing injectivity.\\
15 & Factor pair representations & Compare weak OMP embedding classes by theorem, not the already-known common obstruction.\\
16 & Epic subalgebras & Prove surjectivity or proper epic inclusion in all OML; bounded height varieties alone known.\\
17 & Canonical/MacNeille transfer & Characterize which named varieties preserve the specified completion, separating regular from nonregular host embedding.\\\bottomrule
\end{tabular}
\end{center}

\subsection{Coverage and research map}
The preceding chapters use a common universal-algebraic coverage plan. Table~\ref{tab:map} makes explicit where those topics are addressed and where distinctions of signature or missing physical data prevent a naive transfer.
\begin{table}[htbp]\centering\small
\begin{tabular}{p{.35\linewidth}p{.52\linewidth}}
\toprule
Common topic & Location and qualification\\\midrule
Definition and axioms & Section~2, OL/OML/MOL distinction.\\
Standard models and counterexamples & Section~3, structural class hierarchy and context reconstruction.\\
Subalgebras and embeddings & Sections~6--7, \ref{s:representations}.\\
Homomorphisms, congruence, quotient & Sections~5--6 and categorical chapters (morphism signatures differ).\\
Free objects and presentations & Sections~5--7.\\
Products, coproducts and amalgams & Sections~4,7, and~\ref{s:composition}; coproduct not physical tensor.\\
Center and decomposition & Sections~2,3,6 and~\ref{s:measurements}.\\
Representations & Sections~\ref{s:representations} and~\ref{s:measurements}.\\
Equations and quasi-equations & Section~5; distinguish logic signature and quantifiers.\\
Classification & Sections~3,6,7 and~\ref{s:representations}.\\
Finiteness and completions & Sections~4--6.\\
Decision problems and complexity & Section~5 and~\ref{s:representations}; finite and full models separated.\\
Duality and categorical structure & Structural/categorical methods; not all categorical maps are OML homomorphisms.\\
Other algebra models & Figure~\ref{fig:classes} and Sections~\ref{s:composition},\ref{s:qi}; physical operator data not part of OML.\\
Open questions and applications & Sections~\ref{s:programme},\ref{s:states}--\ref{s:qi}; distinct state, probability, measurement and composition prerequisites.\\\bottomrule
\end{tabular}
\caption{Coverage crosswalk. Topics that require extra structure are not represented as intrinsic operations on every OML.}
\label{tab:map}
\end{table}
\section{Concluding problems}
The central structural questions for free OMLs now include three independent kinds of proof. First, Proposition~\ref{p:finitefree} makes bounded finite-subalgebra classification a single-target problem; Proposition~\ref{p:character} gives a universal restriction absent in arbitrary finite OMLs. Classification after that obstruction, not enumeration of unrelated finite diagrams, is the goal. Second, Theorem~\ref{t:orbit} identifies an exact obstruction to complete embedding, but a free quotient need not transfer its obstruction to the free source. Third, Theorem~\ref{t:moving} identifies the uncountable Boolean question with a universal finite-parameter phenomenon, while Proposition~\ref{p:extension} identifies a precise separating-class extension obligation. Future progress should settle those obligations, or rigorously separate them, rather than infer an answer from one finite model or a revised formulation. Independently of the free structural questions, the height-three and three-variable finite theories in Problem~\ref{q:finite} present sharply formulated boundaries for effective algebraic methods. These are proposed directions and are not presented as exhaustive lists of open questions or as claims of priority.

\end{document}